\documentclass[a4paper]{amsart}
\usepackage[textwidth=398pt,textheight=688pt,centering]{geometry}
\usepackage{amssymb,amsmath,amsthm}
\usepackage[numbers,sort&compress]{natbib}
\usepackage[fleqn,tbtags]{mathtools}
\IfFileExists{mathabx.sty}{\usepackage{mathabx}}{}
\usepackage{pict2e}
\usepackage[expansion=false]{microtype}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdftitle={Approximation of the exponential by integer dilates and the zeros of the Riemann zeta function},pdfauthor={Jan van Neerven}}

\let\le\leqslant
\let\ge\geqslant

\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{proposition}[theorem]{Proposition}
\numberwithin{equation}{section}
\newcommand{\R}{\mathbb R}
\newcommand{\C}{\mathbb C}
\newcommand{\e}{\mathrm e}
\newcommand{\ii}{\mathrm i}
\newcommand{\dd}{\,\mathrm d}
\newcommand{\Rea}{\operatorname{Re}}
\newcommand{\half}{\tfrac12}
\newcommand{\dt}{\,\frac{\mathrm dt}{t}}
\newcommand{\HH}{\mathcal H}
\newcommand{\Cplus}{\C_+}
\newcommand{\N}{\mathbb N}

\newcommand{\fr}[1]{\{#1\}}
\newcommand{\dist}{\operatorname{dist}}

\newcommand{\mell}{\mathcal M}

\newcommand{\one}{\mathbf 1}

\title[Approximation of the exponential by integer dilates]{Approximation of the exponential by integer dilates and the zeros of the Riemann zeta function}
\author{Jan van Neerven}
\address{Delft Institute of Applied Mathematics, Delft University of Technology, P.O. Box 5031, 2600 GA Delft, The Netherlands}
\email{J.M.A.M.vanNeerven@tudelft.nl}
\date{2 January 2027}
\begin{document}
\begin{abstract}
Taking Laplace transforms in the B\'aez-Duarte criterion for the
Riemann hypothesis leads to the problem of approximating $\e^{-z}$
by linear combinations of $b(kz)$, $1\le k\le N$, where
$b(z)=1/z-1/(\e^z-1)$. In the supremum norm with weight $|z|^{1/2}$
on $|\arg z|<\theta$, $0<\theta<\pi/2$, the best error is of order
$1/\log N$. One zero on the critical line suffices for the lower bound.

From the Riemann hypothesis we deduce the matching upper bound
and a uniform asymptotic formula for the weighted error of an explicit
approximation using a smooth cutoff of the M\"obius coefficients.
Each distinct zero $\tfrac12+\ii\gamma$ contributes an oscillation
$\e^{-\ii\gamma\log r}$ in the radius $r=|z|$ whose amplitude depends
on the multiplicity of the zero. On the positive real axis we isolate
this term by multiplying the weighted error by $r^{\ii\gamma}$ and
integrating against $\dd r/r$ from $1/N$ to~$1$. We also compute the
leading constants in the supremum and mean square estimates for this approximation.

Away from the origin the error is $O((\log N)^{-2})$. We determine
the coefficient of $(\log N)^{-2}$ without using the Riemann hypothesis.
\end{abstract}
\maketitle

\section{Introduction}

\subsection{The approximation problem}
In his 1950 thesis Nyman \cite{Nyman} gave a criterion for the Riemann hypothesis in terms of approximation in $L^2(0,1)$ by linear combinations of fractional parts. Beurling \cite{Beurling} related the corresponding problem in $L^p(0,1)$, $1<p<\infty$, to the absence of zeros of the Riemann zeta function in the half-plane $\Rea s>1/p$. A striking feature of the strengthening due to B\'aez-Duarte \cite{BDstrong} is that one can restrict the dilations to the positive integers. In one of its equivalent forms his result reads as follows. Put
\[
  \HH=L^2\bigl((0,\infty),\mathrm du/u^2\bigr),\qquad \chi(u)=\one_{[1,\infty)}(u),\qquad f_k(u)=\fr{u/k},\quad k\in\N,
\]
where $\{v\}=v-\lfloor v\rfloor$ denotes the fractional part of $v$. Then the Riemann hypothesis is equivalent to
\begin{equation}\label{BDcrit}
  \lim_{N\to\infty}\inf_{c_1,\ldots,c_N\in\C}\, \Bigl\|\chi-\sum_{k=1}^N c_k f_k\Bigr\|_{\HH}=0.
\end{equation}
The measure $\mathrm du/u^2$ results from the change of variable $u=1/x$ in the usual formulation on $L^2(0,\infty)$.

In the present paper we study the rate of approximation after taking Laplace transforms. For $\Rea z>0$ put
\[
  \mathcal L h(z)=z\int_0^\infty h(u)\e^{-zu}\dd u .
\]
Then $\mathcal L\chi(z)=\e^{-z}$ and $\mathcal L f_k(z)=b(kz)$, where
\[
  b(z)=\frac1z-\frac1{\e^z-1}.
\]
It is natural to measure the error of approximation on a sector. Indeed, writing $\sigma=\Rea z$ and applying the Cauchy--Schwarz inequality to $h(u)/u$ and $u\e^{-zu}$, we obtain
\[
  |z^{1/2}\mathcal L h(z)| \le |z|^{3/2}\|h\|_{\HH} \Bigl(\int_0^\infty u^2\e^{-2\sigma u}\dd u\Bigr)^{1/2} =\frac12\Bigl(\frac{|z|}{\sigma}\Bigr)^{3/2}\|h\|_{\HH}.
\]
Here the integral equals $2!/(2\sigma)^3$. Thus convergence in \eqref{BDcrit} implies uniform convergence of the weighted transforms on every proper subsector of the right half-plane. We shall see that taking the transform improves the rate of approximation.

Throughout the paper $\Cplus=\{z\in\C:\Rea z>0\}$ and $\Sigma_\theta=\{z\ne0:|\arg z|<\theta\}$, where $0<\theta<\pi/2$. All powers are taken with the principal logarithm. We write $\|f\|_\theta=\sup_{z\in\Sigma_\theta}|f(z)|$ and set
\begin{equation}\label{best}
  E_N(\theta)=\inf_{c_1,\ldots,c_N\in\C}\, \Biggl\|z^{1/2}\Bigl(\e^{-z}-\sum_{k=1}^N c_k b(kz)\Bigr)\Biggr\|_\theta .
\end{equation}
Our first result determines the order of $E_N(\theta)$ as $N\to\infty$. We take $N\ge2$ throughout.

\begin{theorem}\label{sharp}
For every $0<\theta<\pi/2$ there exists a constant $c_\theta>0$ such that
\[
  E_N(\theta)\ge\frac{c_\theta}{\log N}\qquad(N\ge2).
\]
As a consequence of the Riemann hypothesis, the error $F_N$ in \eqref{fn} satisfies
\[
  E_N(\theta)\le\|F_N\|_\theta\le\frac{C_\theta}{\log N}\qquad(N\ge2),
\]
for some constant $C_\theta>0$.
\end{theorem}

For comparison, Burnol's lower bound \cite{Burnol} for the distance in \eqref{BDcrit} is of order $1/\sqrt{\log N}$. Bettin, Conrey and Farmer \cite{BCF} obtained an asymptotic formula for the squared error of a logarithmically weighted M\"obius sum. Their proof uses the Riemann hypothesis and a further assumption on the derivatives of $\zeta$ at its zeros. We shall need no assumption on simplicity, separation, or the sizes of these derivatives.

\subsection{The role of the zeros}
For $\Rea s>1$ the Riemann zeta function is given by $\zeta(s)=\sum_{n\ge1}n^{-s}$. We use the same notation for its meromorphic continuation. Put
\[
  s_t=\half+\ii t,\qquad Z=\{\gamma\in\R:\zeta(s_\gamma)=0\},\qquad \rho_\gamma=s_\gamma,\qquad \kappa_\gamma=\Gamma(\rho_\gamma).
\]
Here $\Gamma(s)=\int_0^\infty x^{s-1}\e^{-x}\dd x$ for $\Rea s>0$. The set $Z$ contains the \emph{distinct} ordinates of both signs. We denote the order of the zero at $\rho_\gamma$ by $m_\gamma$.

The Riemann hypothesis (RH) states that every zero of $\zeta$ in the strip $0<\Rea s<1$ has real part $1/2$. Alp\"oge proved RH in collaboration with Anthropic's Claude \cite{AlpogeRH}. Banks \cite{Banks} gives an exposition of their proof. For a shorter Lean formalisation and its verification we refer to \cite{SernauRH,SutherlandRH}. OpenAI \cite{OpenAIRH} proved the corresponding result for the Dedekind zeta function $\zeta_K$ of every number field $K$. Taking $K=\mathbb Q$ gives a second proof of RH, since $\zeta_{\mathbb Q}=\zeta$. For the verification of OpenAI's Lean proof see \cite{SutherlandERH}.

To see why zeros enter an approximation problem for the exponential, let $R(z)=\e^{-z}-\sum_{k=1}^N c_k b(kz)$. We shall prove in Section~\ref{sec:transforms} that
\begin{equation}\label{firstmell}
  \int_0^\infty x^{s-1}R(x)\dd x =\Gamma(s)\Bigl(1+\zeta(s)\sum_{k=1}^N c_k k^{-s}\Bigr) \qquad(0<\Rea s<1).
\end{equation}
At $s=\rho_\gamma$ the left-hand side is therefore equal to $\kappa_\gamma$ for \emph{every} choice of the coefficients. On the other hand, on an interval $[a,b]$ it is bounded in absolute value by $\|z^{1/2}R\|_\theta\log(b/a)$. If one could take $a=1/N$ and $b=1$ and neglect the two tails, the lower estimate would follow at once. The difficulty is to control the tails independently of the coefficients. We shall do so in Section~\ref{sec:lower} on a somewhat longer interval.

\subsection{An explicit choice of coefficients}
Away from the zeros, \eqref{firstmell} suggests approximating $-1/\zeta(s)$ by the Dirichlet polynomial $\sum_{k=1}^N c_k k^{-s}$. For $\Rea s>1$ the Euler product gives
\[
  \frac1{\zeta(s)}=\prod_{p\ {\rm prime}}(1-p^{-s}) =\sum_{k\ge1}\mu(k)k^{-s}.
\]
Indeed, expanding the absolutely convergent product, each square-free integer $k$ with $j$ prime factors occurs with sign $(-1)^j$ and the other integers do not occur. This defines the M\"obius function $\mu$, with $\mu(1)=1$.

We use a smooth cutoff in the variable $\log k/\log N$. Put
\begin{equation}\label{cutoff}
  g(y)=\exp\Bigl(1-\frac1{1-y^2}\Bigr)\quad(|y|<1),\quad \phi(y)=\e^{-y}g(y),\quad W(y)=2\phi(y)-\phi(2y),
\end{equation}
where $g$ is extended by zero outside $(-1,1)$. We define the coefficients $c_{N,k}$ for $1\le k\le N$ and the corresponding errors by
\begin{equation}\label{fn}
  c_{N,k}=-\mu(k)W\Bigl(\frac{\log k}{\log N}\Bigr),\quad R_N(z)=\e^{-z}-\sum_{k=1}^N c_{N,k}b(kz),\quad F_N(z)=z^{1/2}R_N(z).
\end{equation}
In particular $W(0)=1$, $W'(0)=0$ and $W(y)=0$ for $y\ge1$. The combination $2\phi(y)-\phi(2y)$ cancels the linear term in the Taylor expansion at zero. Indeed $2(\phi(0)+y\phi'(0))-(\phi(0)+2y\phi'(0))=\phi(0)$. In Section~\ref{sec:estimate} the same cancellation will produce a second difference of quotients of zeta functions.

For $m=1,2,\ldots$ set
\begin{equation}\label{Pm}
  P_m(y)=-\frac1{(m-1)!}\frac{\mathrm d^m}{\mathrm dy^m} \bigl[y^{m-1}W(y)\bigr]\quad(0\le y\le1)
\end{equation}
and extend $P_m$ by zero. By Leibniz's rule this is
\[
  P_m(y)=-\sum_{j=1}^m\binom mj\frac{y^{j-1}}{(j-1)!}\,W^{(j)}(y).
\]
Indeed, differentiating $y^{m-1}$ exactly $m-j$ times gives $(m-1)!y^{j-1}/(j-1)!$ for $j\ge1$ and zero for $j=0$. For example $P_1=-W'$ and $P_2=-2W'-yW''$. Since $W'(0)=0$ and all derivatives vanish at $1$, the extensions are continuous. Moreover,
\begin{equation}\label{mass}
  \int_0^1P_m(y)\dd y=1,
\end{equation}
as the derivative of order $m-1$ of $y^{m-1}W(y)$ is zero at $1$ and equals $(m-1)!W(0)$ at zero.

Using RH we obtain the following expansion, in which the order of each zero determines the corresponding profile.

\begin{theorem}\label{profile}
For $0\le\theta<\pi/2$, uniformly in $r>0$ and $|\alpha|\le\theta$, one has
\begin{equation}\label{asym}
  (\log N) F_N(r\e^{\ii\alpha}) =\sum_{\gamma\in Z}\kappa_\gamma\e^{\alpha\gamma-\ii\gamma\log r} P_{m_\gamma}\Bigl(-\frac{\log r}{\log N}\Bigr)+o_\theta(1) \qquad(N\to\infty).
\end{equation}
The series converges absolutely and uniformly.
\end{theorem}

Put $r=\e^{-v}$. The factor $\e^{\ii\gamma v}$ oscillates with period $2\pi/|\gamma|$, whereas the factor $P_{m_\gamma}(v/\log N)$ varies on an interval of length $\log N$. In terms of the radius, the leading term is supported on $1/N\le r\le1$. For any fixed $r>0$ we have $-\log r/\log N\to0$, and so $(\log N) F_N(r\e^{\ii\alpha})\to0$. To see the full size of the error one has to let the radius vary with $N$.

The proof of Theorem~\ref{profile} in Section~\ref{sec:profile} also explains the occurrence of the $m$th derivative in \eqref{Pm}. Section~\ref{sec:constants} gives the precise supremum and mean square asymptotics for the coefficients \eqref{fn}. We leave open the existence of a limit of $(\log N)E_N(\theta)$ for the optimised problem. In Section~\ref{sec:windows} we recover each oscillation by a Mellin average over $[1/N,1]$ and study the effect of shifting the frequency by $\xi/\log N$. Finally, in Section~\ref{sec:fixed} we return to the error at fixed radii. Without using RH we identify the coefficient of $(\log N)^{-2}$ in its asymptotic expansion.

We write $U\lesssim V$ or $U=O(V)$ if $|U|\le CV$. A subscript indicates the allowed dependence of the constant. The notation $|\arg z|\le\theta$ will always exclude the origin.

\section{Fractional parts and their transforms}\label{sec:transforms}

\subsection{The Laplace transform}
The functions $\chi$ and $f_k$ belong to $\HH$. Indeed $\|\chi\|_{\HH}^2=\int_1^\infty u^{-2}\dd u=1$, and the estimates $f_k(u)=u/k$ for $0<u<k$ and $0\le f_k(u)\le1$ for $u\ge k$ give
\[
  \|f_k\|_{\HH}^2\le\int_0^k\frac{\dd u}{k^2} +\int_k^\infty\frac{\dd u}{u^2}=\frac2k.
\]
The bound for $\mathcal L$ in the introduction also justifies holomorphy. On compact subsets of $\Cplus$ differentiation introduces only polynomial factors in $u$, which are absorbed by the exponential.

Clearly $\mathcal L\chi(z)=z\int_1^\infty\e^{-zu}\dd u=\e^{-z}$. To compute $\mathcal L f_k$ we use
\[
  f_k(u)=\frac uk-\sum_{j\ge1}\one_{[jk,\infty)}(u).
\]
Integration by parts gives $z\int_0^\infty u\e^{-zu}\dd u=1/z$. Writing $\sigma=\Rea z$ once more, we have $\sum_{j\ge1}|z|\int_{jk}^\infty\e^{-\sigma u}\dd u =(|z|/\sigma)\sum_{j\ge1}\e^{-\sigma jk}<\infty$. Consequently
\[
  \mathcal L f_k(z)=\frac1{kz}-\sum_{j\ge1}\e^{-jkz} =\frac1{kz}-\frac1{\e^{kz}-1}=b(kz).
\]
At zero we have $\e^z-1=z(1+z/2+O(z^2))$ and hence $b(z)=1/2+O(z)$. At infinity we use $|\e^z-1|\ge\e^{|z|\cos\theta}-1$ for $|\arg z|\le\theta$. This proves
\begin{equation}\label{bbound}
  |b(z)|\lesssim_\theta\min(1,|z|^{-1}) \qquad(|\arg z|\le\theta).
\end{equation}
In particular all the suprema in \eqref{best} are finite.

The same kernel occurs in B\'aez-Duarte's general criterion \cite{BD}. Indeed, the M\"untz transform of $f(x)=\e^{-x}$ is $\sum_{n\ge1}f(nx)-x^{-1}\int_0^\infty f(t)\dd t=-b(x)$. There is also a probabilistic interpretation, due to Darses and Hillion \cite{DH}. If $X$ is exponentially distributed with mean one, then $\mathbb P(X\ge x)=\e^{-x}$. For $x>0$ the identity $\lfloor X/x\rfloor=\sum_{n\ge1}\mathbf1_{\{X\ge nx\}}$ and monotone convergence give
\[
  \mathbb E\{X/x\} =\frac1x-\sum_{n\ge1}\mathbb P(X\ge nx)=b(x).
\]

\subsection{The limiting coefficients}
The reciprocal Euler product suggested the coefficients $-\mu(k)$. There is also a direct way of seeing them in \eqref{BDcrit}. This observation will be useful in interpreting the choice of cutoff.

\begin{proposition}\label{prop:jump}
Suppose $\sum_{k=1}^N a_{N,k} f_k\to\chi$ in $\HH$. Then $a_{N,k}\to-\mu(k)$ for every fixed $k$. In particular, this applies to the coefficients of the orthogonal projections of $\chi$ onto the spans of $f_1,\ldots,f_N$.
\end{proposition}
\begin{proof}
Put $h_N=\sum_{k=1}^N a_{N,k}f_k$ and fix a positive integer $m$. At first sight one might hesitate to infer convergence of jumps from convergence in $\HH$. The point is that on every open unit interval with integer endpoints all our functions are affine. In particular $h_N-\chi$ is affine on $(m-1/4,m)$ and $(m,m+1/4)$.

An affine function with value $a$ at one endpoint of an interval of length $\ell$ has the form $a+bt$, $0<t<\ell$, in a coordinate measured from that endpoint. Completing the square gives
\[
  \int_0^\ell |a+bt|^2\dd t =\frac{\ell^3}{3}\Bigl|b+\frac{3a}{2\ell}\Bigr|^2 +\frac{\ell}{4}|a|^2 .
\]
The weight $u^{-2}$ is bounded below on either of the two intervals. The endpoint values of the difference consequently tend to zero. Subtracting the left-hand limit from the right-hand limit shows that the jump of $h_N$ at $m$ tends to that of $\chi$. The jump of $f_k$ at $m$ is $-1$ when $k$ divides $m$ and zero otherwise. For $N\ge m$ this says
\[
  -\sum_{k\mid m}a_{N,k}\to\mathbf1_{\{1\}}(m),
\]
where $k\mid m$ means that $k$ divides $m$. Now $\sum_{k\mid m}\mu(k)=\mathbf1_{\{1\}}(m)$. Indeed for $m>1$ the sum expands as $\prod_{p\mid m,\ p\ {\rm prime}}(1-1)$. Induction on $m$, separating the term $k=m$ from the proper divisors, gives $a_{N,m}\to-\mu(m)$. More explicitly, once the limits for proper divisors are known, the limit of $a_{N,m}$ is $-\mathbf1_{\{1\}}(m)+\sum_{k\mid m,\ k<m}\mu(k)=-\mu(m)$.

By RH and the B\'aez-Duarte criterion, the distances in \eqref{BDcrit} tend to zero. These distances are precisely the errors of the orthogonal projections, so the projections converge to $\chi$ in $\HH$.
\end{proof}

It is important here to specify the basis. Let $\Pi_N$ denote orthogonal projection onto the span of $f_1,\ldots,f_N$. These functions are linearly independent. Indeed, the jump of $f_k$ at a positive integer $m$ equals $-1$ if $k$ divides $m$, and zero otherwise. A combination which vanishes almost everywhere vanishes on each open unit interval by continuity. Taking its jumps successively at $1,\ldots,N$ shows that every coefficient is zero. Applying Gram--Schmidt in this order therefore gives an orthonormal basis $e_1,\ldots,e_N$ of the span. Write $e_j=\sum_{k=1}^j d_{j,k}f_k$. With the inner product linear in its first argument, the two expansions of the same projection are
\[
  \Pi_N\chi=\sum_{j=1}^N\langle\chi,e_j\rangle e_j =\sum_{k=1}^N a_{N,k} f_k,\qquad a_{N,k}=\sum_{j=k}^N\langle\chi,e_j\rangle d_{j,k}.
\]
In particular, $a_{N,k}$ is the coefficient that multiplies $b(kz)$ after transforming the projection. The orthonormal coordinate $\langle\chi,e_j\rangle$ is independent of $N$ once $N\ge j$. For the coefficients \eqref{fn} the same limit at each fixed $k$ follows from $W(0)=1$. No identification of these coefficients with the projection coefficients for finite $N$ is needed.

\subsection{The Mellin transform}
We use the convention $\mell f(s)=\int_0^\infty x^{s-1}f(x)\dd x$. For $\Rea s>1$ the integrals of the absolute values of $x^{s-1}\e^{-nx}$ sum to $\Gamma(\Rea s)\zeta(\Rea s)<\infty$, as is seen by putting $v=nx$. Thus
\[
  \Gamma(s)\zeta(s) =\int_0^\infty\frac{x^{s-1}}{\e^x-1}\dd x =\int_0^1 x^{s-1}\Bigl(\frac1{\e^x-1}-\frac1x\Bigr)\dd x +\frac1{s-1}+\int_1^\infty\frac{x^{s-1}}{\e^x-1}\dd x .
\]
The two integrals in the last expression are holomorphic for $\Rea s>0$ by \eqref{bbound} at zero and exponential decay at infinity. For $0<\Rea s<1$ we may write $1/(s-1)=-\int_1^\infty x^{s-2}\dd x$. Analytic continuation gives
\[
  \mell b(s)=-\Gamma(s)\zeta(s),\qquad \mell[b(k\,\cdot)](s)=-k^{-s}\Gamma(s)\zeta(s).
\]
This proves \eqref{firstmell}. Since $b(x)>0$ for $x>0$ by $\e^x>1+x$, we also see that $\zeta(1/2)<0$ and hence $0\notin Z$.

The connection with Fourier analysis becomes transparent on putting $x=\e^{-v}$. For an arbitrary residual $R$ as in \eqref{firstmell} let $F(z)=z^{1/2}R(z)$. Then
\begin{equation}\label{Mfourier}
  \mell R(s_t)=\int_0^\infty x^{\ii t}F(x)\,\frac{\mathrm dx}{x} =\int_\R \e^{-\ii tv} F(\e^{-v})\dd v .
\end{equation}
This explains the occurrence of the critical line. It also gives a convenient form of Mellin inversion, which we record for later use.

\begin{lemma}\label{lem:inv}
Let $H_R(t)=\mell R(s_t)$. Then for $z\in\Cplus$,
\begin{equation}\label{mellin}
  F(z)=\frac1{2\pi}\int_\R H_R(t)z^{-\ii t}\dd t.
\end{equation}
The integral converges absolutely and uniformly for $|\arg z|\le\theta$.
\end{lemma}
\begin{proof}
By \eqref{bbound}, $|F(\e^{-v})|\le C_R\e^{-|v|/2}$. To check integrability of its Fourier transform we use the elementary bound $|\zeta(s_t)|\lesssim 2+|t|$. Indeed, for $\Rea s>1$ we have
\[
  \zeta(s)=s\int_1^\infty\lfloor x\rfloor x^{-s-1}\dd x =\frac{s}{s-1}-s\int_1^\infty\{x\}x^{-s-1}\dd x .
\]
The first equality follows by summing $s\int_n^\infty x^{-s-1}\dd x$. The last integral continues to $\Rea s>0$ and has modulus at most $1/\Rea s$. Euler's reflection formula gives the exact identity
\begin{equation}\label{gam}
  |\Gamma(s_t)|^2=\Gamma(s_t)\Gamma(1-s_t) =\frac{\pi}{\cosh(\pi t)},
\end{equation}
since $\sin(\pi/2+\ii\pi t)=\cosh(\pi t)$. The Dirichlet polynomial in \eqref{firstmell} has modulus at most $\sum_{k\le N}|c_k|/\sqrt k$. Consequently
\[
  |H_R(t)z^{-\ii t}|\le C_R(2+|t|)\e^{-(\pi/2-\theta)|t|} \qquad(|\arg z|\le\theta).
\]
Fourier inversion in \eqref{Mfourier} proves \eqref{mellin} on the positive ray. The majorant proves holomorphy of the integral on $\Cplus$, and the identity theorem completes the proof.
\end{proof}

\section{A lower bound for arbitrary coefficients}\label{sec:lower}

Choose a critical-line zero $\rho_\gamma$. The existence of such zeros is Hardy's theorem \cite[Chapter~X]{Titch}. We retain the notation $R,F$ of Section~\ref{sec:transforms} and put
\[
  E=\|F\|_\theta,\qquad S=\sum_{k=1}^N c_k/k.
\]
The following estimates are uniform in $N$ and the $c_k$. This uniformity is essential since the infimum in \eqref{best} imposes no bounds on the coefficients.

\begin{lemma}\label{largetail}
There is an $a>1$ depending only on $\theta$ such that
\[
  |S|\lesssim_\theta E,\qquad |R(z)|\lesssim_\theta E(\e^{a-\Rea z}+|z|^{-1}) \qquad(\Rea z\ge a).
\]
\end{lemma}
\begin{proof}
The integrality of the dilations allows us to write
\[
  R(z)=B(\e^{-z})-\frac S z,\qquad B(y)=y+\sum_{k=1}^N c_k\frac{y^k}{1-y^k}\quad(|y|<1).
\]
Translation by $2\pi\ii$ leaves the first term unchanged. Choose $a>\max(1,2\pi/\tan\theta)$, so that the segment $a+\ii[0,2\pi]$ lies in $\Sigma_\theta$. Subtracting the values at its endpoints gives
\[
  R(a)-R(a+2\pi\ii)=S\bigl((a+2\pi\ii)^{-1}-a^{-1}\bigr).
\]
The left-hand side is bounded in modulus by $2E/\sqrt a$ and the factor multiplying $S$ is nonzero. This gives the first assertion. As $z$ runs through the segment, $\e^{-z}$ describes the circle $|y|=\e^{-a}$. On it we have $|B(y)|\le E/\sqrt a+|S|/a$. Since $B(0)=0$, the function $B(y)/y$ has a removable singularity at zero. The maximum principle gives $|B(y)|\lesssim_\theta E\e^a |y|$ for $|y|\le\e^{-a}$. Substituting $y=\e^{-z}$ proves the second assertion.
\end{proof}

\begin{lemma}\label{smalltail}
One has $|R(x)|\lesssim_\theta N^3 E$ for $0<x\le N^{-6}$.
\end{lemma}
\begin{proof}
The bound $|R(x)|\le E/\sqrt x$ deteriorates as $x\downarrow0$. We shall use the fact that, after subtracting the pole at $y=1$ from $B$, the numerator of the resulting rational function has controlled degree. Put
\[
  U(y)=B(y)-S\frac{y}{1-y},\qquad Q_k(y)=1+\cdots+y^{k-1},\qquad Q=\prod_{k=1}^N Q_k,\qquad P=QU,
\]
where $Q_1=1$. Since $1-y^k=(1-y)Q_k(y)$,
\[
  (1-y)P(y)=y(1-y)Q(y) +\sum_{k=1}^N c_k y^k\prod_{l\ne k}Q_l(y)-SyQ(y).
\]
The right-hand side is a polynomial with value $Q(1)(\sum_k c_k/k-S)=0$ at $1$. Thus $P$ is a polynomial. Writing $d=\deg Q=N(N-1)/2$, the degrees on the right are at most $d+2$, $d+1$ and $d+1$, respectively. It follows that $\deg P\le d+1\le N^2$.

On $I=[1-N^{-2},1]$ we have $y^{k-1}\le Q_k(y)/k\le1$, by averaging the $k$ powers of $y$. Multiplying these inequalities and using $\log(1-N^{-2})\ge-2N^{-2}$ gives
\begin{equation}\label{Qlower}
  \e^{-1}\le y^d\le Q(y)/Q(1)\le1 .
\end{equation}
For $y=\e^{-x}$ we have
\[
  U(y)=R(x)+S\Bigl(\frac1x-\frac1{\e^x-1}\Bigr)=R(x)+Sb(x).
\]
Since $1-y\le x$ and $b$ is bounded on the positive ray, we deduce from Lemma~\ref{largetail} that
\begin{equation}\label{weightedP}
  \sqrt{1-y}\,|P(y)|\lesssim_\theta E Q(1)\qquad(y\in I).
\end{equation}

It remains to remove the factor $\sqrt{1-y}$. We give the short argument since it explains the exponent $6$ in the choice of radius. We need only the endpoint case of Markov's polynomial inequality,
\begin{equation}\label{endmarkov}
  |p'(1)|\le n^2\|p\|_{[-1,1]}\qquad(\deg p\le n).
\end{equation}
For $n\ge1$ interpolate at $x_j=\cos(j\pi/n)$, $0\le j\le n$. The Lagrange polynomials $\ell_j(x)=\prod_{k\ne j}(x-x_k)/(x_j-x_k)$ satisfy $(-1)^j\ell_j'(1)>0$. Indeed, for $j>0$ the derivative at $1$ removes the factor $x-1$ in the numerator, all other numerator factors are positive and exactly $j$ denominator factors are negative. For $j=0$ we have $\ell_0'(1)=\sum_{k=1}^n(1-x_k)^{-1}$. The function $T_n$ defined by $T_n(\cos t)=\cos(nt)$ is a polynomial of degree $n$ by the recurrence $T_{n+1}(x)=2xT_n(x)-T_{n-1}(x)$ with $T_0=1$, $T_1(x)=x$. This Chebyshev polynomial takes the values $(-1)^j$ at the nodes. Thus, by interpolation,
\[
  \sum_{j=0}^n|\ell_j'(1)|=\sum_{j=0}^n(-1)^j\ell_j'(1) =T_n'(1)=\lim_{t\to0}\frac{n\sin(nt)}{\sin t}=n^2.
\]
Applying the triangle inequality to $p'(1)=\sum_j p(x_j)\ell_j'(1)$ proves \eqref{endmarkov}, also for complex coefficients.

Write $b_0=1-N^{-2}$. For $y$ in the right half of $I$, rescale \eqref{endmarkov} to the interval $[b_0,y]$, taking $n=N^2$. Then
\[
  |P'(y)|\le\frac{2N^4}{y-b_0}\|P\|_I\le4N^6\|P\|_I .
\]
Choose $y_0\in I$ where $|P|$ is maximal and put $y_1=\min(y_0,1-1/(8N^6))$. If $y_1<y_0$, the interval $[y_1,y_0]$ lies in the right half of $I$. Hence in either case
\[
  |P(y_1)|\ge\|P\|_I-\frac{4N^6}{8N^6}\|P\|_I=\half\|P\|_I, \qquad \sqrt{1-y_1}\ge\frac1{\sqrt8\,N^3}.
\]
It follows from \eqref{weightedP} and \eqref{Qlower} that $\|P\|_I\lesssim_\theta N^3 E Q(1)$ and $\|U\|_I\lesssim_\theta N^3E$. For $0<x\le N^{-6}$ we have $\e^{-x}\in I$. Using $R(x)=U(\e^{-x})-Sb(x)$ finishes the proof.
\end{proof}

\begin{proof}[Proof of the lower estimate in Theorem~\ref{sharp}]
We prove the more precise assertion
\begin{equation}\label{obstruct}
  \liminf_{N\to\infty} (\log N) E_N(\theta) \ge \frac16\sup_{\gamma\in Z}\e^{\theta|\gamma|}|\kappa_\gamma|.
\end{equation}
For $|\alpha|\le\theta$ one has
\begin{equation}\label{rotated}
  \int_0^\infty x^{\rho_\gamma-1}R(x\e^{\ii\alpha})\dd x =\e^{-\ii\alpha\rho_\gamma}\kappa_\gamma .
\end{equation}
Indeed, by \eqref{firstmell} this holds at $\alpha=0$. Rotating the contour for $z^{\rho_\gamma-1}R(z)$ from the positive ray to the ray of argument $\alpha$ produces the factor $\e^{\ii\alpha\rho_\gamma}$ upon setting $z=x\e^{\ii\alpha}$. The integrals on arcs of radii $\varepsilon$ and $B$ are $O(\sqrt\varepsilon)$ and $O(1/\sqrt B)$, respectively, since $R$ is bounded at zero and $O(1/|z|)$ at infinity. For this identity the constants may depend on the coefficients.

Choose $\alpha=\theta\operatorname{sgn}\gamma$, so that $\alpha\gamma=\theta|\gamma|$. Put $h=N^{-6}$ and $D=a/\cos\theta$. On $[h,D]$ the integrand in \eqref{rotated} is bounded in modulus by $E/x$, also on the boundary rays by continuity. This part therefore contributes at most $E(6\log N+\log D)$. On $[D,\infty)$ Lemma~\ref{largetail} gives the bound
\[
  C_\theta E\int_D^\infty \bigl(x^{-1/2}\e^{a-x\cos\theta}+x^{-3/2}\bigr)\dd x \lesssim_\theta E .
\]

At the small end Lemma~\ref{smalltail} is available only on the positive ray. We therefore turn the contour back to that ray at radius $h$. In absolute value the integral over $(0,h)$ in \eqref{rotated} is bounded by
\[
  \e^{\alpha\gamma}\int_0^h x^{-1/2}|R(x)|\dd x + E\int_0^\theta \e^{(\theta-\beta)|\gamma|}\dd\beta .
\]
Indeed the modulus of $z^{\rho_\gamma-1}$ on the connecting arc $z=h\e^{\ii\beta\operatorname{sgn}\gamma}$ is $h^{-1/2}\e^{-\beta|\gamma|}$, that of $R(z)$ is at most $E/\sqrt h$, and the element of arc length is $h\dd\beta$. The prefactor from the rotation is $\e^{\alpha\gamma}$. The first integral before multiplication is at most $2C_\theta N^3 E\sqrt h=2C_\theta E$. Thus for each fixed $\gamma$ we have proved
\[
  \e^{\theta|\gamma|}|\kappa_\gamma| \le (6\log N+C_{\theta,\gamma})E .
\]
The dependence of the constant on $\gamma$ is harmless. Taking the infimum in the coefficients and fixing any one zero proves the lower estimate for all $N\ge2$, since $\log N\ge\log 2$. Taking the limit inferior first and then the supremum over $\gamma$ proves \eqref{obstruct}.
\end{proof}

\section{Concentration of the Mellin transform}\label{sec:estimate}

We now turn to the explicit coefficients \eqref{fn}. In this and the next section we use the fact that, by RH, all nontrivial zeros lie on the line of Mellin inversion. Write
\[
  H_N(t)=\mell R_N(s_t),\quad M_N(t)=\frac{H_N(t)}{\Gamma(s_t)},\quad d(t)=\min\bigl(1,\dist(t,Z)\bigr),\quad T=2+|t|.
\]
By \eqref{firstmell} we have $M_N(\gamma)=1$ at every $\gamma\in Z$. The following estimate describes how rapidly $H_N$ decreases as one moves away from the ordinates. It will be used twice, first to prove the upper estimate and then to justify a passage to the limit near each zero.

\begin{proposition}\label{envelope}
For each $0\le\theta<\pi/2$ there are constants $a_\theta>0$ and $C_\theta$ such that
\begin{equation}\label{pointwise}
  |H_N(t)|\e^{\theta|t|}\le \frac{C_\theta\e^{-a_\theta|t|}}{1+(d(t)\log N)^2} \qquad(t\in\R,\ N\ge2).
\end{equation}
\end{proposition}

There is no lower bound on the spacing of the zeros in this assertion. If two ordinates are very close we simply use the distance to the nearer one. The proof will make use of two elementary consequences of the product formula for the completed zeta function.

\subsection{Local estimates for the zeta function}
In sums over $\rho$ the nontrivial zeros are counted with multiplicity. This convention differs from that for sums over $\gamma\in Z$.

\begin{lemma}\label{zeta}
Put $J_t=\{\rho:\,|\operatorname{Im}\rho-t|\le2\}$, counted with multiplicity. Then $\#J_t\lesssim\log T$. On $|z-s_t|\le1/4$,
\[
  \frac{\zeta'}{\zeta}(z)=\sum_{\rho\in J_t}\frac1{z-\rho}+h_t(z), \qquad |h_t(z)|\lesssim\log T .
\]
Moreover, for $0<d\le1/4$,
\begin{equation}\label{reciprocal}
  |1/\zeta(\tfrac12+d+\ii t)|\le T^{C\log(2/d)} .
\end{equation}
The reciprocal has polynomial growth in $|\operatorname{Im}z|$ on each closed vertical strip contained in $\Rea z>1/2$.
\end{lemma}
\begin{proof}
We use the Hadamard product for the completed zeta function $\xi(z)=\tfrac12 z(z-1)\pi^{-z/2}\Gamma(z/2)\zeta(z)$ \cite[Chapter~II]{Titch}. Its logarithmic derivative can be written in two ways,
\[
  \frac{\xi'}{\xi}(z) =c+\sum_\rho\Bigl(\frac1{z-\rho}+\frac1\rho\Bigr) =\frac1z+\frac1{z-1}-\frac{\log\pi}{2} +\frac12\frac{\Gamma'}{\Gamma}(z/2)+\frac{\zeta'}{\zeta}(z).
\]
Here $\sum_\rho|\rho|^{-2}<\infty$. At $p=2+\ii t$ logarithmic differentiation of the Euler product gives
\[
  \Bigl|\frac{\zeta'}{\zeta}(p)\Bigr| \le\sum_{\ell\ {\rm prime}}\sum_{j\ge1}\frac{\log\ell}{\ell^{2j}} \le\sum_{n\ge2}\frac{\log n}{n^2}<\infty .
\]
The logarithmic derivative of the gamma factor is $O(\log T)$ by Stirling's formula. Consequently $|\xi'(p)/\xi(p)|\lesssim\log T$. By RH every $\rho$ has real part $1/2$, so that
\[
  \Rea\frac1\rho=\frac1{2|\rho|^2},\qquad \Rea\frac1{p-\rho} =\frac{3/2}{(3/2)^2+(t-\operatorname{Im}\rho)^2}.
\]
The first terms have finite sum. The second terms are positive, and taking real parts in the logarithmic derivative therefore gives
\[
  \sum_\rho \frac1{1+(t-\operatorname{Im}\rho)^2}\lesssim\log T .
\]
Each zero in $J_t$ contributes at least $1/5$, proving the counting estimate. Subtracting the logarithmic derivative at $p$ from that at $z$ removes the constant terms in the Hadamard expansion. For $|z-s_t|\le1/4$ and $\rho\notin J_t$, the difference of the two simple fractions is $(p-z)/((z-\rho)(p-\rho))$. The numerator is bounded. Writing $d_\rho=|t-\operatorname{Im}\rho|>2$, we have $|z-\rho|\ge d_\rho-1/4$ and $|p-\rho|\ge d_\rho$. The difference is therefore bounded by $C/(1+d_\rho^2)$, which is summable with bound $O(\log T)$ by the preceding estimate. The terms $(p-\rho)^{-1}$ for $\rho\in J_t$ contribute $O(\log T)$. Removing the elementary factors of $\xi$ costs $O(\log T)$ on this disc by Stirling's formula and compactness at bounded heights. This proves the asserted expansion, with the poles removed in the difference defining $h_t$.

For $|t|\ge2$ the same subtraction works on the horizontal segment from $p$ to $\tfrac12+d+\ii t$. The denominators from zeros outside $J_t$ are bounded below by $|t-\operatorname{Im}\rho|$, and the factors $z$ and $z-1$ stay away from zero. Write $q=\tfrac12+d+\ii t$. Integrating the real part from $q$ to $p$ gives
\[
  \log\frac{|\zeta(p)|}{|\zeta(q)|} =\sum_{\rho\in J_t}\log\frac{|p-\rho|}{|q-\rho|}+O(\log T).
\]
The numerator in each quotient is bounded by an absolute constant and the denominator is at least $d$. Since $1/\zeta(p)$ is bounded by the reciprocal Dirichlet series and there are $O(\log T)$ terms, exponentiation gives \eqref{reciprocal}. At bounded heights the reciprocal is meromorphic on a neighbourhood of the compact rectangle $1/2\le\Rea z\le 3/4$, $|\operatorname{Im}z|\le2$. On multiplying it by the finite product of the zero factors for the poles in a slightly larger rectangle, we obtain a bounded holomorphic function on the smaller rectangle. Each zero factor has modulus at least $d$ at $q$, so the bound there is $C_0d^{-M}$ for a fixed integer $M$. As $T\ge2$, this is absorbed in \eqref{reciprocal} by increasing $C$. For $|t|\ge2$ the integration argument also works for $1/4\le d\le3/2$, since $|q-\rho|\ge1/4$ there. For $|t|\le2$ and the same range of $d$, the reciprocal is bounded by compactness, as the pole of $\zeta$ at $1$ is a zero of the reciprocal. Together with absolute convergence of the reciprocal Dirichlet series for $\Rea z\ge2$ this gives the claimed polynomial growth.
\end{proof}

\subsection{An integral of second differences}
Set
\[
  D_j(s)=\sum_{n\ge1}\mu(n)n^{-s}\phi(j\log n/\log N)\quad(j=1,2),\qquad k(v)=\frac1{2\pi}\int_\R g(y)\e^{\ii vy}\dd y .
\]
Both Dirichlet sums are finite. The minus sign in $c_{N,k}$, together with \eqref{firstmell}, gives
\[
  M_N(t)=1-\zeta(s_t)\bigl(2D_1(s_t)-D_2(s_t)\bigr).
\]
We need a little more than rapid polynomial decay of $k$.

\begin{lemma}\label{bump}
For suitable positive constants $C,c$ and all $j\ge0$ one has
\[
  \|g^{(j)}\|_\infty+\|W^{(j)}\|_\infty\le C^{j+1}(j!)^2,\qquad |k(v)|\le C\e^{-c\sqrt{|v|}}.
\]
\end{lemma}
\begin{proof}
Set $d=1-|y|$ for $|y|<1$. On $|z-y|\le d/4$ the decomposition $(1-z^2)^{-1}=\tfrac12((1-z)^{-1}+(1+z)^{-1})$ gives $\Rea(1-z^2)^{-1}\ge c/d$. Indeed, if $y\ge0$, then $\Rea(1-z)\ge3d/4$ and $|1-z|\le5d/4$. Thus $\Rea(1/(1-z))\ge(3d/4)/(5d/4)^2$ and $\Rea(1/(1+z))>0$. For $y<0$ interchange the two terms. Cauchy's estimate therefore gives
\[
  |g^{(m)}(y)|\le C m! (4/d)^m\e^{-c/d}.
\]
In particular each derivative tends to zero at either endpoint. For $m\ge1$, the maximum of $x^m\e^{-x}$ on $x>0$ is $(m/\e)^m\le m!$. Applying this with $x=c/d$ gives $|g^{(m)}(y)|\le C^{m+1}(m!)^2$, also valid for $m=0$. The same estimate holds for $W$ by Leibniz's rule. In fact on $[-1,1]$ all derivatives of $\e^{-y}$ are bounded by $\e$, the binomial coefficients sum to $2^m$, and differentiation of $\phi(2y)$ gives the additional factor $2^m$. There are no boundary terms in integration by parts. For $v\ne0$ we obtain $|k(v)|\le C^{m+1}(m!)^2/|v|^m$. Since $m!\le m^m$, we may take $m=\lfloor c_0\sqrt{|v|}\rfloor$ with $Cc_0^2<1/2$. For large $|v|$ the last bound is at most $C2^{-m}$, which yields the claimed decay after changing the constant on a bounded interval.
\end{proof}

Put $w=(1+\ii v)/\log N$. By Fourier inversion,
\[
  \int_\R k(v)\dd v=g(0)=1,\qquad \phi(j\log n/\log N)=\int_\R k(v)n^{-jw}\dd v.
\]
For $\Rea s>1$ we may insert the latter formula in $D_j$ and interchange the sum and the integral. Indeed, the absolute sum after integration is at most $\|k\|_1\sum_n n^{-\Rea s-j/\log N}$. We get
\begin{equation}\label{Dj}
  D_j(s)=\int_\R k(v)\sum_{n\ge1}\mu(n)n^{-s-jw}\dd v =\int_\R \frac{k(v)}{\zeta(s+jw)}\dd v .
\end{equation}
It is the \emph{last} expression in \eqref{Dj} which we continue. By RH and the classical zero-free line theorem for $\Rea s=1$ \cite[Chapter~III]{Titch}, the reciprocal is holomorphic to the right of the critical line and vanishes at $1$. For fixed $N$ and $s$ in a compact subset of $\Rea s>1/2-j/\log N$, the numbers $s+jw$ lie in a closed vertical strip to the right of that line. Lemma~\ref{zeta} bounds the reciprocal there by a fixed polynomial in $1+|v|$. Lemma~\ref{bump} and the identity theorem now show that $D_j(s)$ equals the last integral in \eqref{Dj} throughout this half-plane, which contains all $s_t$.

For $j=1,2$ and real $t,v$ put
\[
  A_j(t,v)=\frac{\zeta(s_t)}{\zeta(s_t+jw)},\qquad \Delta(t,v)=1-2A_1(t,v)+A_2(t,v).
\]
Here and below the quotient means the product with the holomorphic reciprocal. It follows that
\begin{equation}\label{second}
  M_N(t)=\int_\R k(v)\Delta(t,v)\dd v .
\end{equation}
If $t\notin Z$, this is an average of second differences of the function $h\mapsto\zeta(s_t)/\zeta(s_t+h)$ with step $w$. At a zero the formula still holds, with $\Delta(t,v)=1$.

\subsection{The estimate in terms of distance to the zeros}
\begin{proof}[Proof of Proposition~\ref{envelope}]
We may assume $\log N\ge32$. For the finitely many remaining $N$ the bound in the proof of Lemma~\ref{lem:inv} suffices since $d(t)\le1$. Write $V=3+|v|$. We first consider the range $|v|\le(\log N)/16$, so that $2|w|\le1/4$. We claim that
\begin{equation}\label{minbound}
  |\Delta(t,v)|\le C T^{C\log V} \min\Bigl(1,\frac{|w|^2}{d(t)^2}\Bigr),
\end{equation}
where the minimum is interpreted as $1$ if $d(t)=0$.

To prove this, divide $\zeta(z)$ by the local factors $\prod_{\rho\in J_t}(z-\rho)$. On $|z-s_t|\le1/4$ the resulting function is holomorphic and zero-free, and its logarithmic derivative is $h_t$ of Lemma~\ref{zeta}. Integrating along the segment from $s_t$ to $s_t+h$ gives
\begin{equation}\label{ratio}
  \Bigl|\frac{\zeta(s_t)}{\zeta(s_t+h)}\Bigr| \le \e^{C|h|\log T} \prod_{\rho\in J_t}\frac{|s_t-\rho|}{|s_t+h-\rho|}
\end{equation}
whenever $|h|\le1/4$ and the denominator is nonzero. For $h=jw$, $j=1,2$, each denominator in the product is at least $j/\log N$ by RH. The triangle inequality bounds each quotient by $1+|w|\log N=1+|1+\ii v|\le V$. As there are at most $C\log T$ factors, this proves $|\Delta(t,v)|\le C T^{C\log V}$.

If $|w|\ge d(t)/16$, this bound implies \eqref{minbound} by increasing the constant by a factor $16^2$. Suppose now that $|w|<d(t)/16$. On $|h|\le d(t)/4$ every denominator in \eqref{ratio} is at least $\tfrac34|s_t-\rho|$. Consequently
\[
  f(h)=\frac{\zeta(s_t)}{\zeta(s_t+h)} \quad\text{is holomorphic there and}\quad |f(h)|\le C T^C .
\]
In the Taylor series $f(h)=\sum_{n\ge0}a_nh^n$ we therefore have $|a_n|\le C T^C(4/d(t))^n$. Since $f(0)=1$, the constant and linear terms cancel, giving
\[
  |\Delta(t,v)|=\Bigl|\sum_{n\ge2}(2^n-2)a_n w^n\Bigr| \le C T^C\sum_{n\ge2}\Bigl(\frac{8|w|}{d(t)}\Bigr)^n \lesssim T^C\frac{|w|^2}{d(t)^2}.
\]
The geometric ratio is less than $1/2$. This proves \eqref{minbound}.

For $|v|>(\log N)/16$ we use \eqref{reciprocal} with $d=j/\log N$ and $|\zeta(s_t)|\lesssim T$. Since $2+|t+jv/\log N|\le TV$ and $\log(2\log N)\lesssim\log V$ in this range, we obtain
\[
  |A_j(t,v)|\le CT(TV)^{C\log(2\log N)} \le C\e^{C\log^2 V} T^{C\log V}.
\]
We can combine the two ranges. For $|v|\le(\log N)/16$ use
\[
  (1+(d(t)\log N)^2)\min\Bigl(1,\frac{|w|^2}{d(t)^2}\Bigr) \le 1+|w|^2(\log N)^2=2+v^2 .
\]
For $|v|>(\log N)/16$ use $1+(d(t)\log N)^2\le1+256v^2$. Absorbing these polynomial factors in the exponential gives, for all $t,v$,
\begin{equation}\label{major}
  (1+(d(t)\log N)^2)|\Delta(t,v)|\le C\e^{C\log^2 V} T^{C\log V}.
\end{equation}
Finally, for every $\varepsilon>0$ the inequality $\log T\lesssim\sqrt T$ and completion of the square give $C\log V\log T\le\varepsilon |t|+C_\varepsilon\log^2 V$. By Lemma~\ref{bump} the integral of $|k(v)|\exp(C_\varepsilon\log^2 V)$ is finite, since $\log^2 V=o(\sqrt{|v|})$ at infinity. Integrating \eqref{major} against $|k|$ and using \eqref{second} proves
\[
  |M_N(t)|\lesssim_\varepsilon \frac{\e^{\varepsilon|t|}}{1+(d(t)\log N)^2}.
\]
In view of \eqref{gam} we may take $\varepsilon=a_\theta=(\pi/2-\theta)/2$ to obtain \eqref{pointwise}.
\end{proof}

\begin{corollary}\label{density}
For $0\le\theta<\pi/2$ and compact $K\subset\R\setminus Z$ one has
\begin{equation}\label{estimates}
  \int_\R |H_N(t)|\e^{\theta|t|}\dd t\lesssim_\theta (\log N)^{-1}, \qquad \sup_{t\in K}|H_N(t)|\lesssim_K (\log N)^{-2}.
\end{equation}
\end{corollary}
\begin{proof}
On $K$ the function $d$ has a positive minimum. For the first estimate observe that
\[
  \frac1{1+(d(t)\log N)^2} \le \frac1{1+(\log N)^2}+ \sum_{\gamma\in Z,\,|t-\gamma|<1} \frac1{1+(t-\gamma)^2(\log N)^2}.
\]
Indeed, if $d(t)<1$ the term for the nearest ordinate occurs on the right. For $|t-\gamma|<1$ we have $\e^{-a|t|}\le\e^a\e^{-a|\gamma|}$, and
\[
  \int_\R\frac{\mathrm dt}{1+(t-\gamma)^2(\log N)^2} =\frac1{\log N}\int_\R\frac{\mathrm du}{1+u^2}=\frac{\pi}{\log N} .
\]
With $a=a_\theta$ the integral in \eqref{estimates} is therefore at most a constant times
\[
  \frac{2}{a(1+(\log N)^2)}+\frac{\pi\e^a}{\log N} \sum_{\gamma\in Z}\e^{-a|\gamma|}.
\]
The series is finite by Lemma~\ref{zeta}, on grouping the ordinates in intervals of length one.
\end{proof}

\begin{proof}[Proof of the upper estimate in Theorem~\ref{sharp}]
The coefficients \eqref{fn} are admissible in \eqref{best}. By Lemma~\ref{lem:inv} and Corollary~\ref{density},
\[
  E_N(\theta)\le\|F_N\|_\theta \le\frac1{2\pi}\int_\R|H_N(t)|\e^{\theta|t|}\dd t \lesssim_\theta (\log N)^{-1}.\qedhere
\]
\end{proof}

\section{The contribution of a zero}\label{sec:profile}

Proposition~\ref{envelope} singles out the scale $1/\log N$ in the frequency variable. We first calculate the limit on this scale at a fixed zero. We then show that these local calculations account for the whole inverse Mellin integral.

\subsection{The local limit}
Let
\[
  U_m(y)=\frac{y^{m-1}}{(m-1)!}W(y)\quad(0\le y\le1),\qquad B_m(\tau)=\int_0^1 P_m(y)\e^{-\ii\tau y}\dd y .
\]
By \eqref{Pm} we have $P_m=-U_m^{(m)}$ on $(0,1)$. At $1$ all derivatives of $U_m$ vanish. At $0$ those of order less than $m-1$ vanish, and $U_m^{(m-1)}(0)=1$. Integration by parts therefore gives
\begin{equation}\label{B}
  B_m(\tau)=1-(\ii\tau)^m\int_0^1 U_m(y)\e^{-\ii\tau y}\dd y .
\end{equation}
Indeed, after the first integration we have
\[
  B_m(\tau)=1-\ii\tau\int_0^1 U_m^{(m-1)}(y)\e^{-\ii\tau y}\dd y.
\]
Each further integration contributes a factor $\ii\tau$ and no boundary term. In particular $B_m(0)=1$, and for $1\le j<m$ we obtain by differentiation at zero $\int_0^1 y^jP_m(y)\dd y=0$. In fact, the order of the zero can be recovered from the limiting profile. Since $\phi$ is nonincreasing on $[0,\infty)$, we have $W(y)=2\phi(y)-\phi(2y)\ge\phi(y)>0$ for $0\le y<1$. Hence $\int_0^1 U_m(y)\dd y>0$, and \eqref{B} shows that $1-B_m$ has a zero of order exactly $m$ at the origin.

\begin{lemma}\label{local-profile}
For $\gamma\in Z$ and $m=m_\gamma$ one has
\[
  \lim_{N\to\infty}M_N\Bigl(\gamma+\frac{\tau}{\log N}\Bigr)=B_m(\tau)
\]
locally uniformly in $\tau\in\R$.
\end{lemma}
\begin{proof}
Write $\zeta(s)=(s-\rho_\gamma)^m h(s)$ in a neighbourhood of $\rho_\gamma$, with $h$ holomorphic and $h(\rho_\gamma)\ne0$. Put $q=1+\ii v$. For fixed $v$ and $\tau$ in a bounded interval we have, for sufficiently large $N$,
\begin{equation}\label{localquot}
  A_j\Bigl(\gamma+\frac{\tau}{\log N},v\Bigr) =\Bigl(\frac{\ii\tau}{\ii\tau+jq}\Bigr)^m \frac{h(\rho_\gamma+\ii\tau/\log N)} {h(\rho_\gamma+(\ii\tau+jq)/\log N)} \qquad (j=1,2).
\end{equation}
The quotient on the right tends uniformly to $1$, and the modulus of $\ii\tau+jq$ is at least $j$. For $t$ in a bounded interval, \eqref{major} bounds $|\Delta(t,v)|$ by $C\exp(C\log^2(3+|v|))$, with a constant depending on the interval. This is integrable against $|k(v)|$ by Lemma~\ref{bump}. Taking the supremum of the error over a compact $\tau$-interval inside the $v$-integral in \eqref{second}, dominated convergence gives the locally uniform limit
\[
  \int_\R k(v)\Biggl[1-2\Bigl(\frac{\ii\tau}{\ii\tau+q}\Bigr)^m +\Bigl(\frac{\ii\tau}{\ii\tau+2q}\Bigr)^m\Biggr]\dd v .
\]

We compute this integral before inverting the Fourier transform. Since $\Rea(\ii\tau+jq)=j>0$, the gamma integral gives
\[
  \frac1{(\ii\tau+jq)^m} =\int_0^\infty\frac{y^{m-1}}{(m-1)!}\, \e^{-\ii\tau y}\e^{-jqy}\dd y .
\]
We may interchange the $v$- and $y$-integrals since the integral of the absolute value after multiplication by $k(v)$ is $\|k\|_1/j^m$. Fourier inversion gives
\[
  \int_\R k(v)\e^{-jqy}\dd v=\e^{-jy}g(jy)=\phi(jy).
\]
Consequently the two nonconstant terms give
\[
  -(\ii\tau)^m\int_0^\infty \frac{y^{m-1}}{(m-1)!}\bigl(2\phi(y)-\phi(2y)\bigr) \e^{-\ii\tau y}\dd y .
\]
The expression in parentheses is $W(y)$ and vanishes for $y\ge1$. Adding the constant term $\int_\R k(v)\dd v=1$ gives \eqref{B}.
\end{proof}

The function $P_m$ is continuous on $\R$ and smooth on $[0,1]$ when one-sided derivatives are taken at the endpoints. Integrating twice by parts, using $P_m(0)=P_m(1)=0$ in the first step, gives
\[
  |B_m(\tau)|\le \frac{|P_m'(0+)|+|P_m'(1-)|+\int_0^1|P_m''(y)|\dd y}{|\tau|^2} \qquad(\tau\ne0).
\]
Since $|B_m(\tau)|\le\|P_m\|_1$, Fourier inversion gives
\begin{equation}\label{invB}
  P_m(y)=\frac1{2\pi}\int_\R B_m(\tau)\e^{\ii\tau y}\dd\tau \qquad(y\in\R).
\end{equation}

\subsection{Summing the contributions}
\begin{proof}[Proof of Theorem~\ref{profile}]
For each $\gamma\in Z$ let
\[
  I_\gamma=\{t\in\R:|t-\gamma|<1,\ |t-\gamma|<|t-\beta|\ \hbox{for all }\beta\in Z\setminus\{\gamma\}\}.
\]
These are disjoint open intervals, each containing its defining ordinate as an interior point since $Z$ is closed and discrete. Outside their union we have $d(t)=1$ except possibly at midpoints of pairs of ordinates, a countable set. By \eqref{pointwise} the contribution of this complement to $(\log N) F_N(r\e^{\ii\alpha})$ is at most
\[
  \frac{C_\theta\log N}{2\pi(1+(\log N)^2)}\int_\R\e^{-a_\theta|t|}\dd t =O_\theta((\log N)^{-1}).
\]

For $\tau\in\R$ put $t=\gamma+\tau/\log N$ and set
\[
  K_{\gamma,N}(\tau,\alpha)=\one_{I_\gamma}(t)H_N(t)\e^{\alpha t}.
\]
For each fixed $\gamma,\tau$ the indicator eventually equals one. It follows from Lemma~\ref{local-profile} and continuity of $\Gamma$ that, uniformly for $|\alpha|\le\theta$,
\[
  K_{\gamma,N}(\tau,\alpha)\to K_\gamma(\tau,\alpha):= \kappa_\gamma\e^{\alpha\gamma} B_{m_\gamma}(\tau).
\]
The advantage of the intervals $I_\gamma$ is that on each such interval the distance $d(t)$ is exactly $|\tau|/\log N$. Also $|t|\ge|\gamma|-1$. Consequently \eqref{pointwise} gives
\begin{equation}\label{kernelbound}
  \sup_{|\alpha|\le\theta}|K_{\gamma,N}(\tau,\alpha)| \le C_\theta\e^{a_\theta} \frac{\e^{-a_\theta|\gamma|}}{1+\tau^2}.
\end{equation}
The same bound holds for $K_\gamma$. The right-hand side is integrable in $\tau$ and summable over $\gamma$ by Lemma~\ref{zeta}. Thus dominated convergence gives
\begin{equation}\label{Loneconv}
  \lim_{N\to\infty}\sum_{\gamma\in Z}\int_\R \sup_{|\alpha|\le\theta}|K_{\gamma,N}(\tau,\alpha) -K_\gamma(\tau,\alpha)|\dd\tau=0 .
\end{equation}
In particular \eqref{invB} and \eqref{kernelbound}, with the sign of $\alpha$ chosen according to that of $\gamma$, give
\begin{equation}\label{summable}
  \sum_{\gamma\in Z}|\kappa_\gamma|\e^{\theta|\gamma|} \|P_{m_\gamma}\|_\infty<\infty .
\end{equation}

Put $y=-\log r/\log N$. In the inverse transform \eqref{mellin} the contribution of $I_\gamma$ to $(\log N) F_N(r\e^{\ii\alpha})$ is
\[
  \frac{\e^{-\ii\gamma\log r}}{2\pi} \int_\R K_{\gamma,N}(\tau,\alpha)\e^{\ii\tau y}\dd\tau .
\]
Here the Jacobian $1/\log N$ cancels the factor $\log N$. Both phases have modulus one for every $r>0$. Hence by \eqref{Loneconv} we may replace $K_{\gamma,N}$ by $K_\gamma$ in the sum of these integrals with an error tending to zero uniformly in $r$ and $\alpha$. Formula \eqref{invB} now gives \eqref{asym}, and \eqref{summable} proves the asserted absolute and uniform convergence.
\end{proof}

\section{The leading constants for the explicit coefficients}\label{sec:constants}
On the scale $r=N^{-y}$ the profiles vary with $y$, while the phases vary with $y\log N$. In the supremum norm we are free to adjust the logarithmic radius by a bounded amount. Such an adjustment has a vanishing effect on $y$, but allows the phases to visit every neighbourhood in their orbit closure. In the squared norm the same phases instead remove the off-diagonal terms by oscillation.

\subsection{The two limits}
The arithmetic relations between the ordinates enter through a compact group. We make no assumption on these relations. Write $\mathbb T=\{w\in\C:\,|w|=1\}$ and let $\mathcal G$ be the closure in $\mathbb T^Z$ of the subgroup $\Omega(v)=(\e^{\ii\gamma v})_{\gamma\in Z}$, $v\in\R$. For a nonempty compact set $J\subset(-\pi/2,\pi/2)$ define
\[
  C_W(J)=\max_{y\in[0,1],\,\alpha\in J,\,\omega\in\mathcal G}\, \Bigl|\sum_{\gamma\in Z}\kappa_\gamma\e^{\alpha\gamma} \omega_\gamma P_{m_\gamma}(y)\Bigr|.
\]
We give $\mathbb T^Z$ the product topology. Thus a neighbourhood of a phase vector can be specified by requiring closeness in finitely many coordinates. The group $\mathcal G$ is compact as a closed subset of a product of compact spaces. For a finite sum the function being maximised is continuous, and \eqref{summable} gives uniform convergence. The maximum is therefore attained.

\begin{corollary}[Supremum norm and squared error]\label{constants}
For the coefficients in \eqref{fn} one has
\begin{equation}\label{supconstant}
  (\log N)\sup_{r>0,\,\alpha\in J}|F_N(r\e^{\ii\alpha})|\to C_W(J)>0,
\end{equation}
\begin{equation}\label{square}
  (\log N)\int_0^\infty |R_N(x)|^2\dd x\to D_W:=\sum_{\gamma\in Z}|\kappa_\gamma|^2\int_0^1 |P_{m_\gamma}(y)|^2\dd y\in(0,\infty).
\end{equation}
In particular, the optimised error satisfies
\begin{equation}\label{optimised}
  \frac16\sup_{\gamma\in Z}\e^{\theta|\gamma|}|\kappa_\gamma| \le\liminf_N (\log N) E_N(\theta)\le\limsup_N (\log N) E_N(\theta) \le C_W([-\theta,\theta]).
\end{equation}
\end{corollary}
\begin{proof}[Proof of \eqref{supconstant} and \eqref{optimised}]
The limit superior in \eqref{supconstant} is bounded by $C_W(J)$ by \eqref{asym}. For the reverse inequality take a maximising triple $(y,\alpha,\omega)$. For any open neighbourhood $V$ of $\omega$, finitely many translates $\Omega(v_j)V$ cover $\mathcal G$. Indeed, for each $\eta\in\mathcal G$, density gives $\Omega(v)\in\eta V^{-1}$ for some $v$, that is, $\eta\in\Omega(v)V$. The translates thus form an open cover, and compactness gives a finite subcover. For each $N$ choose $j$ such that $\Omega(y\log N)\in\Omega(v_j)V$. Setting $v=y\log N-v_j$ we obtain
\[
  \Omega(v)=\Omega(v_j)^{-1}\Omega(y\log N)\in V,\qquad \Bigl|\frac{v}{\log N}-y\Bigr|\le\frac{\max_j|v_j|}{\log N}.
\]
More explicitly, given $\varepsilon>0$, continuity at the maximising triple gives a neighbourhood $V$ of $\omega$ and a $\delta>0$ on which changing the phase to any point of $V$ and $y$ by less than $\delta$ changes the value by less than $\varepsilon$. Here the profiles are extended continuously by zero outside $[0,1]$. For this fixed $V$ the preceding bound gives $|v/\log N-y|<\delta$ for every sufficiently large $N$. Formula \eqref{asym} at $r=\e^{-v}$ therefore gives the desired lower limit after $\varepsilon\downarrow0$. To prove positivity, fix $\alpha\in J$, choose one $\gamma_0\in Z$ and a $y$ for which $P_{m_{\gamma_0}}(y)\ne0$, using \eqref{mass}. The mean over $0\le v\le T$ of the series defining $C_W(J)$ at $\Omega(v)$ times $\e^{-\ii\gamma_0 v}$ tends as $T\to\infty$ to its nonzero $\gamma_0$-coefficient, by termwise integration and \eqref{summable}. For a different ordinate $\beta$, the mean of the corresponding phase has modulus at most $2/(T|\beta-\gamma_0|)$ and tends to zero. For $\gamma_0$ it is identically one. This calculation shows that the series cannot vanish identically on the orbit, so $C_W(J)>0$. For $J=[-\theta,\theta]$ the supremum in \eqref{supconstant} equals $\|F_N\|_\theta$ by continuity up to the two rays. Since $E_N(\theta)\le\|F_N\|_\theta$, \eqref{optimised} follows from \eqref{supconstant} and \eqref{obstruct}.
\end{proof}

\subsection{Mean square convergence}
\begin{proof}[Proof of \eqref{square}]
The remainder in \eqref{asym} is uniform, but the interval of logarithmic radii has infinite length. We first show that we can restrict the integration to an interval of length $O(\log N)$. Since $|c_{N,k}|\le\|W\|_\infty$, \eqref{bbound} gives the two estimates
\[
  |R_N(z)|\lesssim_\theta 1+\sum_{k\le N}1\lesssim N,\qquad |R_N(z)|\lesssim_\theta\frac1{|z|} \Bigl(1+\sum_{k\le N}\frac1k\Bigr) \lesssim\frac{1+\log N}{|z|}.
\]
In the second estimate we used boundedness of $r\e^{-r\cos\theta}$. Multiplication by $|z|^{1/2}$ gives
\begin{equation}\label{tails}
  |F_N(r\e^{\ii\alpha})|\lesssim_\theta \min(Nr^{1/2},(1+\log N)r^{-1/2})\qquad(|\alpha|\le\theta).
\end{equation}
The substitution $x=\e^{-v}$ gives $\int_0^\infty|R_N(x)|^2\dd x=\int_\R|F_N(\e^{-v})|^2\dd v$. For $v>4\log N$ the first bound of \eqref{tails}, squared, is $C N^2\e^{-v}$. For $v<-4\log N$ the second gives $C(1+\log N)^2\e^v$. Integration gives
\[
  (\log N)\int_{|v|>4\log N}|F_N(\e^{-v})|^2\dd v \le C\frac{\log N}{N^4}\bigl(N^2+(1+\log N)^2\bigr)=o(1).
\]
On the remaining interval we put $v=y\log N$. Thus
\[
  (\log N)\int_0^\infty|R_N(x)|^2\dd x =\int_{-4}^4|(\log N)F_N(N^{-y})|^2\dd y+o(1).
\]
The series in \eqref{asym} is uniformly bounded by \eqref{summable}, so replacing $(\log N)F_N(N^{-y})$ by the series changes the last integral by $o(1)$. For a finite sum, expansion of the square gives for each pair of distinct ordinates, apart from the two gamma factors, the integral
\[
  \int_0^1 P_{m_\gamma}(y)\overline{P_{m_{\gamma'}}(y)} \e^{\ii(\gamma-\gamma')y\log N}\dd y .
\]
It tends to zero by the Riemann--Lebesgue lemma. For equal ordinates the phase is one and the integral is independent of $N$. To pass to the full series, put $b_\gamma=|\kappa_\gamma|\|P_{m_\gamma}\|_\infty$. The sum of the absolute bounds on the double series is at most $(\sum_\gamma b_\gamma)^2$, finite by \eqref{summable}. Dominated convergence therefore leaves just the diagonal in \eqref{square}. Each of its integrals is at least one, since by \eqref{mass} and Cauchy--Schwarz, $1=|\int_0^1P_m|^2\le\int_0^1|P_m|^2$.
\end{proof}

\subsection{Comparison with the Nyman--Beurling problem}
The appearance of the factor $|\kappa_\gamma|^2$ in \eqref{square} can be understood by comparing two applications of Plancherel's theorem. For $h\in\HH$ the change of variable $u=\e^v$ gives
\[
  \|h\|_{\HH}^2=\int_\R|\e^{-v/2}h(\e^v)|^2\dd v,\qquad \int_\R\e^{-\ii tv}\e^{-v/2}h(\e^v)\dd v =\int_0^\infty h(u)u^{-s_t-1}\dd u
\]
whenever the latter integrals converge absolutely. For $\chi$ the last integral is $1/s_t$. For $f_1$ and $0<\Rea s<1$, splitting at $1$ and using the integral formula for $\zeta$ in the proof of Lemma~\ref{lem:inv} gives
\[
  \int_0^\infty\{u\}u^{-s-1}\dd u =\frac1{1-s}+\frac1{s-1}-\frac{\zeta(s)}s=-\frac{\zeta(s)}s.
\]
Substitution of $u=kv$ contributes $k^{-s}$ for $f_k$. Consequently, if $h=\chi-\sum_{k=1}^N c_kf_k$ and $P(s)=\sum_{k=1}^N c_k k^{-s}$, Plancherel's theorem gives
\[
  \|h\|_\HH^2 =\frac1{2\pi}\int_\R |1+\zeta(s_t)P(s_t)|^2\frac{\mathrm dt}{|s_t|^2},\quad \|\mathcal L h\|_{L^2(0,\infty)}^2 =\frac1{2\pi}\int_\R |1+\zeta(s_t)P(s_t)|^2 \frac{\pi}{\cosh(\pi t)}\dd t .
\]
For the second identity use \eqref{firstmell}, \eqref{Mfourier} and \eqref{gam}. The same Dirichlet polynomial occurs in both integrals. The exponential decay of the second weight allows us to sum the individual contributions by \eqref{kernelbound}. For the classical weight, see \cite{Burnol,BCF}. The local expressions \eqref{B} and $\int_0^1|P_m|^2$ also occur, for a general cutoff, in \cite[Section~7.2, equations (69) and (70)]{online}.

\section{Mellin averages on a finite interval}\label{sec:windows}

The main term of \eqref{asym} is supported on $1/N\le r\le1$. This suggests testing the error on precisely this interval. If we multiply by $t^{\ii\gamma}$ and integrate against $\mathrm dt/t$, the phase of the $\gamma$-term cancels. Its amplitude has integral one in the rescaled variable, even at a multiple zero.

\subsection{The transition near an ordinate}
For $u\in\R$ put $G_{N,u}(z)=\int_{1/N}^1 t^{\ii u}F_N(tz)\dd t/t$. The logarithmic length $\log N$ of this window compensates for the size $1/\log N$ of $F_N$. Its interaction with the oscillations in \eqref{asym} depends on the distance from $u$ to a zero ordinate.

\begin{theorem}[Mellin averages at and away from a zero]\label{windows}
Fix $0<\theta<\pi/2$. For each $\gamma\in Z$,
\begin{equation}\label{wins}
  G_{N,\gamma}(z)\to\kappa_\gamma z^{-\ii\gamma} \quad\text{locally uniformly on }\Rea z>0.
\end{equation}
More generally, if $\xi$ ranges over a fixed compact subset of $\R$, then
\begin{equation}\label{detune}
  G_{N,\gamma+\xi/\log N}(z) =\kappa_\gamma z^{-\ii\gamma} \int_0^1\e^{-\ii\xi y}P_{m_\gamma} \Bigl(y-\frac{\log|z|}{\log N}\Bigr)\dd y+o(1)
\end{equation}
uniformly in $\xi$ and in all $z\ne0$ with $|\arg z|\le\theta$. For every compact nonempty $K\subset\R\setminus Z$,
\begin{equation}\label{off}
  \sup_{u\in K}\ \sup_{r>0,\,|\alpha|\le\theta} |G_{N,u}(r\e^{\ii\alpha})|\lesssim_{K,\theta}(\log N)^{-1}.
\end{equation}
\end{theorem}
\begin{proof}
Put $t=N^{-y}$ and $a=\log|z|/\log N$. Then $\mathrm dt/t=-(\log N)\dd y$ and
\[
  -\frac{\log|tz|}{\log N}=y-a,\qquad t^{\ii u}(tz)^{-\ii\beta}=N^{\ii(\beta-u)y}z^{-\ii\beta}.
\]
It follows from Theorem~\ref{profile} that
\[
  G_{N,u}(z)=\sum_{\beta\in Z}\kappa_\beta z^{-\ii\beta} \int_0^1\e^{\ii(\beta-u)y\log N} P_{m_\beta}(y-a)\dd y+o_\theta(1).
\]
The error is uniform in all $u,z$ under consideration because the interval in $y$ has length one. For a fixed $\beta\ne\gamma$ and $u=\gamma+\xi/\log N$, put $b=(\beta-\gamma)\log N-\xi$ and $P=P_{m_\beta}$. The extension of $P$ by zero is absolutely continuous, since it is continuous and piecewise smooth with bounded derivative. For $b\ne0$, integration by parts gives
\[
  \Bigl|\int_0^1\e^{\ii by}P(y-a)\dd y\Bigr| \le\frac{|P(1-a)|+|P(-a)|+\int_0^1|P'(y-a)|\dd y}{|b|} \le\frac{2\|P\|_\infty+\|P'\|_1}{|(\beta-\gamma)\log N-\xi|}.
\]
This tends to zero uniformly in $a$ and in bounded $\xi$. The bound \eqref{summable} permits us to discard the tail uniformly before taking this limit for each of the finitely many remaining terms. The term $\beta=\gamma$ gives \eqref{detune}. On compact subsets of the half-plane $a\to0$ uniformly. Taking $\xi=0$, \eqref{wins} follows from uniform continuity and \eqref{mass}. For bounded $\xi$, the integral in \eqref{detune} tends there uniformly to $B_{m_\gamma}(\xi)=\int_0^1P_{m_\gamma}(y)\e^{-\ii\xi y}\dd y$. Figure~\ref{fig:scales} illustrates both functions for $m_\gamma=1$.

For $u$ in a compact set away from $Z$, the profile expansion would give convergence to zero, with its $o(1)$ remainder. To obtain the rate in \eqref{off} we return to the Mellin transform itself. By \eqref{mellin} and Fubini's theorem,
\[
  G_{N,u}(z)=\frac1{2\pi}\int_\R H_N(v)z^{-\ii v} \Biggl(\int_{1/N}^1 t^{\ii(u-v)}\,\frac{\dd t}{t}\Biggr)\dd v .
\]
Indeed the scale interval has logarithmic length $\log N$ and $|H_N(v)|\e^{\theta|v|}$ is integrable. After the substitution $x=-\log t$, the inner integral becomes $\int_0^{\log N}\e^{-\ii(u-v)x}\dd x$. It equals $\log N$ at $v=u$ and $(1-\e^{-\ii (u-v)\log N})/(\ii(u-v))$ elsewhere. The inner factor has modulus at most $\log N$, and at most $2/|u-v|$ when $u\ne v$. The closed discrete set $Z$ has positive distance from $K$. Choose $d>0$ such that the closed $d$-neighbourhood $E$ of $K$ is disjoint from $Z$. On this compact neighbourhood $\sup_E|H_N|\lesssim_E (\log N)^{-2}$ by Corollary~\ref{density}. Its contribution is at most $\frac{C_E}{\log N}\int_E\e^{\theta|v|}\dd v \lesssim_{K,\theta}(\log N)^{-1}$, since $|z^{-\ii v}|\le\e^{\theta|v|}$. Outside $E$ the inner factor is bounded by $2/d$, and the weighted integral in \eqref{estimates} gives the same estimate.
\end{proof}

\begin{figure}[htbp]
\centering
\setlength{\unitlength}{0.86pt}
\begin{picture}(443,109)
\linethickness{0.35pt}
\put(24,23){\line(1,0){169}}
\put(260,23){\line(1,0){169}}
\put(24,16){\line(0,1){74}}
\put(260,23){\line(0,1){67}}
\put(24,20){\line(0,1){3}}
\put(24,15){\makebox(0,0)[t]{\scriptsize $0$}}
\put(108.5,20){\line(0,1){3}}
\put(108.5,15){\makebox(0,0)[t]{\scriptsize $\tfrac12$}}
\put(193,20){\line(0,1){3}}
\put(193,15){\makebox(0,0)[t]{\scriptsize $1$}}
\put(260,20){\line(0,1){3}}
\put(260,15){\makebox(0,0)[t]{\scriptsize $0$}}
\put(316.33,20){\line(0,1){3}}
\put(316.33,15){\makebox(0,0)[t]{\scriptsize $10$}}
\put(372.67,20){\line(0,1){3}}
\put(372.67,15){\makebox(0,0)[t]{\scriptsize $20$}}
\put(429,20){\line(0,1){3}}
\put(429,15){\makebox(0,0)[t]{\scriptsize $30$}}
\put(21,23){\line(1,0){3}}
\put(18,23){\makebox(0,0)[r]{\scriptsize $0$}}
\put(21,48){\line(1,0){3}}
\put(18,48){\makebox(0,0)[r]{\scriptsize $1$}}
\put(21,73){\line(1,0){3}}
\put(18,73){\makebox(0,0)[r]{\scriptsize $2$}}
\put(257,23){\line(1,0){3}}
\put(254,23){\makebox(0,0)[r]{\scriptsize $0$}}
\put(257,55.0){\line(1,0){3}}
\put(254,55.0){\makebox(0,0)[r]{\scriptsize $\tfrac12$}}
\put(257,87){\line(1,0){3}}
\put(254,87){\makebox(0,0)[r]{\scriptsize $1$}}
\put(25,100){\makebox(0,0)[l]{\small $P_1(y)$}}
\put(260,100){\makebox(0,0)[l]{\small $|B_1(\xi)|$}}
\put(202,23){\makebox(0,0)[l]{\small $y$}}
\put(437,23){\makebox(0,0)[l]{\small $\xi$}}
\linethickness{0.85pt}
\polyline(24.00,23.00)(24.94,22.73)(25.88,22.49)(26.82,22.26)(27.76,22.06)(28.69,21.87)(29.63,21.70)(30.57,21.55)(31.51,21.41)(32.45,21.28)(33.39,21.17)(34.33,21.07)(35.27,20.98)(36.21,20.90)(37.14,20.83)(38.08,20.76)(39.02,20.71)(39.96,20.66)(40.90,20.62)(41.84,20.58)(42.78,20.55)(43.72,20.52)(44.66,20.49)(45.59,20.47)(46.53,20.45)(47.47,20.43)(48.41,20.41)(49.35,20.40)(50.29,20.38)(51.23,20.36)(52.17,20.34)(53.11,20.32)(54.04,20.30)(54.98,20.28)(55.92,20.25)(56.86,20.23)(57.80,20.20)(58.74,20.16)(59.68,20.13)(60.62,20.09)(61.56,20.04)(62.49,20.00)(63.43,19.95)(64.37,19.90)(65.31,19.85)(66.25,19.79)(67.19,19.74)(68.13,19.68)(69.07,19.63)(70.01,19.58)(70.94,19.53)(71.88,19.49)(72.82,19.45)(73.76,19.43)(74.70,19.42)(75.64,19.43)(76.58,19.46)(77.52,19.52)(78.46,19.61)(79.39,19.75)(80.33,19.93)(81.27,20.17)(82.21,20.48)(83.15,20.87)(84.09,21.36)(85.03,21.96)(85.97,22.70)(86.91,23.60)(87.84,24.67)(88.78,25.96)(89.72,27.50)(90.66,29.31)(91.60,31.44)(92.54,33.92)(93.48,36.80)(94.42,40.11)(95.36,43.87)(96.29,48.09)(97.23,52.73)(98.17,57.74)(99.11,62.96)(100.05,68.17)(100.99,73.07)(101.93,77.25)(102.87,80.35)(103.81,82.19)(104.74,82.95)(105.68,83.14)(106.62,83.22)(107.56,83.29)(108.50,83.36)(109.44,83.43)(110.38,83.50)(111.32,83.57)(112.26,83.64)(113.19,83.71)(114.13,83.77)(115.07,83.84)(116.01,83.91)(116.95,83.97)(117.89,84.03)(118.83,84.09)(119.77,84.15)(120.71,84.21)(121.64,84.26)(122.58,84.31)(123.52,84.36)(124.46,84.40)(125.40,84.44)(126.34,84.48)(127.28,84.51)(128.22,84.53)(129.16,84.55)(130.09,84.56)(131.03,84.56)(131.97,84.55)(132.91,84.54)(133.85,84.51)(134.79,84.48)(135.73,84.43)(136.67,84.36)(137.61,84.29)(138.54,84.19)(139.48,84.08)(140.42,83.95)(141.36,83.80)(142.30,83.63)(143.24,83.43)(144.18,83.21)(145.12,82.96)(146.06,82.68)(146.99,82.36)(147.93,82.01)(148.87,81.61)(149.81,81.18)(150.75,80.70)(151.69,80.17)(152.63,79.59)(153.57,78.95)(154.51,78.25)(155.44,77.48)(156.38,76.65)(157.32,75.74)(158.26,74.75)(159.20,73.68)(160.14,72.51)(161.08,71.26)(162.02,69.90)(162.96,68.45)(163.89,66.88)(164.83,65.21)(165.77,63.42)(166.71,61.51)(167.65,59.50)(168.59,57.37)(169.53,55.13)(170.47,52.79)(171.41,50.36)(172.34,47.86)(173.28,45.29)(174.22,42.70)(175.16,40.11)(176.10,37.56)(177.04,35.08)(177.98,32.73)(178.92,30.56)(179.86,28.62)(180.79,26.95)(181.73,25.59)(182.67,24.55)(183.61,23.82)(184.55,23.37)(185.49,23.13)(186.43,23.03)(187.37,23.01)(188.31,23.00)(189.24,23.00)(190.18,23.00)(191.12,23.00)(192.06,23.00)(193.00,23.00)

\polyline(260.00,87.00)(261.13,86.99)(262.25,86.95)(263.38,86.89)(264.51,86.80)(265.63,86.69)(266.76,86.54)(267.89,86.38)(269.01,86.18)(270.14,85.95)(271.27,85.70)(272.39,85.41)(273.52,85.09)(274.65,84.74)(275.77,84.36)(276.90,83.94)(278.03,83.48)(279.15,82.98)(280.28,82.45)(281.41,81.88)(282.53,81.27)(283.66,80.62)(284.79,79.93)(285.91,79.20)(287.04,78.43)(288.17,77.61)(289.29,76.76)(290.42,75.87)(291.55,74.94)(292.67,73.97)(293.80,72.97)(294.93,71.92)(296.05,70.85)(297.18,69.74)(298.31,68.60)(299.43,67.43)(300.56,66.23)(301.69,65.00)(302.81,63.76)(303.94,62.49)(305.07,61.20)(306.19,59.89)(307.32,58.58)(308.45,57.25)(309.57,55.91)(310.70,54.56)(311.83,53.21)(312.95,51.86)(314.08,50.52)(315.21,49.17)(316.33,47.83)(317.46,46.51)(318.59,45.19)(319.71,43.89)(320.84,42.60)(321.97,41.33)(323.09,40.09)(324.22,38.86)(325.35,37.66)(326.47,36.49)(327.60,35.34)(328.73,34.23)(329.85,33.14)(330.98,32.09)(332.11,31.08)(333.23,30.11)(334.36,29.18)(335.49,28.31)(336.61,27.50)(337.74,26.76)(338.87,26.13)(339.99,25.65)(341.12,25.38)(342.25,25.36)(343.37,25.56)(344.50,25.91)(345.63,26.35)(346.75,26.84)(347.88,27.33)(349.01,27.83)(350.13,28.32)(351.26,28.78)(352.39,29.23)(353.51,29.66)(354.64,30.07)(355.77,30.45)(356.89,30.81)(358.02,31.14)(359.15,31.45)(360.27,31.74)(361.40,32.00)(362.53,32.23)(363.65,32.44)(364.78,32.63)(365.91,32.79)(367.03,32.93)(368.16,33.05)(369.29,33.14)(370.41,33.21)(371.54,33.25)(372.67,33.28)(373.79,33.28)(374.92,33.25)(376.05,33.21)(377.17,33.15)(378.30,33.06)(379.43,32.96)(380.55,32.84)(381.68,32.70)(382.81,32.54)(383.93,32.36)(385.06,32.17)(386.19,31.96)(387.31,31.73)(388.44,31.50)(389.57,31.25)(390.69,30.99)(391.82,30.72)(392.95,30.44)(394.07,30.15)(395.20,29.86)(396.33,29.56)(397.45,29.25)(398.58,28.95)(399.71,28.64)(400.83,28.33)(401.96,28.03)(403.09,27.72)(404.21,27.43)(405.34,27.14)(406.47,26.85)(407.59,26.58)(408.72,26.32)(409.85,26.08)(410.97,25.86)(412.10,25.66)(413.23,25.48)(414.35,25.33)(415.48,25.22)(416.61,25.13)(417.73,25.09)(418.86,25.07)(419.99,25.09)(421.11,25.13)(422.24,25.20)(423.37,25.28)(424.49,25.37)(425.62,25.47)(426.75,25.58)(427.87,25.69)(429.00,25.80)

\end{picture}
\caption{The contribution of a simple zero as a function of scale and frequency. On the left $y=-\log r/\log N$. On the right $\xi=(u-\gamma)\log N$ and $z=1$ in \eqref{detune}. The value $B_1(0)=1$ is the signed area under the left-hand curve.}
\label{fig:scales}
\end{figure}

\subsection{The part outside the interval}
There is an exact identity behind \eqref{wins}. For every $N$ and $\gamma\in Z$, \eqref{firstmell} gives, without using RH, $H_N(\gamma)=\kappa_\gamma$ and hence
\[
  \int_0^\infty t^{\ii\gamma}F_N(tz)\,\frac{\dd t}{t} =\kappa_\gamma z^{-\ii\gamma}\qquad(\Rea z>0).
\]
Substitution proves the formula on the positive axis. Holomorphy, with \eqref{tails} as a locally uniform integrable majorant, extends it to the half-plane.

This identity admits an interpretation in terms of weighted Calder\'on formulas. For the kernel $\psi(z)=z^{1/2}b(z)$ and the weight $w_u(t)=t^{\ii u}$, $u\in\R$, we have
\[
  \int_0^\infty w_u(t)\psi(tz)\dt
  =-\Gamma(s_u)\zeta(s_u)z^{-\ii u}\qquad(\Rea z>0).
\]
For $u=\gamma\in Z$ each term $z^{1/2}b(kz)=k^{-1/2}\psi(kz)$ therefore contributes zero to the full Mellin integral of $F_N$. Only the contribution of the exponential remains. In \cite[Theorem~7.2\,(1)]{HP} we use these weights and the logarithmic moments of the kernel to construct a selfadjoint Hilbert--P\'olya operator whose eigenvalues are the ordinates of the zeros on the critical line, counted with their multiplicities.

For the coefficients \eqref{fn} the two tails outside $[1/N,1]$ can be estimated separately. Indeed, the bounds \eqref{tails} and the expansion \eqref{asym} give
\begin{equation}\label{abstail}
  \lim_{N\to\infty} \Bigl(\int_0^{1/N}+\int_1^\infty\Bigr)|F_N(tz)|\dt=0
\end{equation}
locally uniformly in $z\in\Cplus$. To see this, fix a compact subset of $\Cplus$, on which $|z|$ is bounded above and bounded away from zero. Put $v=-\log t$. By \eqref{tails} the contributions from $v>4\log N$ and $v<-4\log N$ are bounded by constant multiples of
\[
  N\int_{4\log N}^\infty\e^{-v/2}\dd v=\frac2N,\qquad (1+\log N)\int_{-\infty}^{-4\log N}\e^{v/2}\dd v =\frac{2(1+\log N)}{N^2},
\]
respectively. The constants are uniform on the chosen compact set. For $|v|\le4\log N$ change variables to $y=v/\log N$. By \eqref{asym} and \eqref{summable} the integrand in $y$ is bounded, with a uniform $o(1)$ remainder. Its leading part is supported on $[a,a+1]$, where $a=\log|z|/\log N$. The portion of this interval outside $[0,1]$ has length at most $|a|\to0$ on each compact set. This proves \eqref{abstail}.

On the interval $[1/N,1]$ itself cancellation does occur. We saw in Section~\ref{sec:transforms} that $0\notin Z$. Thus \eqref{off} applied to $K=\{0\}$ shows that the untwisted integral tends to zero. On the other hand, for each $\gamma\in Z$ we have $|t^{\ii\gamma}|=1$, and hence
\[
  \liminf_{N\to\infty}\int_{1/N}^1|F_N(tz)|\,\frac{\dd t}{t} \ge \lim_{N\to\infty}|G_{N,\gamma}(z)| = |\kappa_\gamma z^{-\ii\gamma}|>0 .
\]

\section{The error at fixed radii}\label{sec:fixed}
At any fixed $z\in\Cplus$ Theorem~\ref{profile} gives $F_N(z)=o(1/\log N)$. The theorem alone does not give the next term, since its remainder could be larger than $(\log N)^{-2}$. A direct calculation gives this term uniformly away from the origin without using RH. Euler's constant is $\gamma_{\rm E}=\lim_{n\to\infty} (\sum_{k=1}^n k^{-1}-\log n)$.

\begin{proposition}[Expansion away from the origin]\label{fixed}
For $\Rea z>0$ define
\[
  H(z)=-2\gamma_{\rm E}z^{-1/2} -z^{1/2}\sum_{k\ge2}\frac{\mu(k)(\log k)^2}{\e^{kz}-1}.
\]
For each $r_0>0$ and $0<\theta<\pi/2$,
\[
  \sup_{|z|\ge r_0,\,|\arg z|\le\theta} \Bigl|F_N(z)-\frac{H(z)}{(\log N)^2}\Bigr|=O_{r_0,\theta}((\log N)^{-3}).
\]
\end{proposition}
\begin{proof}
We begin with the identity
\begin{equation}\label{lambert}
  \sum_{k\ge1}\frac{\mu(k)}{\e^{kz}-1}=\e^{-z} \qquad(\Rea z>0).
\end{equation}
Indeed, expanding each denominator in a geometric series is justified by
\[
  \sum_{k,j\ge1}|\mu(k)|\e^{-kj\Rea z} \le\frac1{1-\e^{-\Rea z}}\sum_{k\ge1}\e^{-k\Rea z}<\infty .
\]
The coefficient of $\e^{-nz}$ in the resulting sum is $\sum_{k\mid n}\mu(k)=\one_{\{1\}}(n)$, proving \eqref{lambert}. Substituting the two terms defining $b$ into \eqref{fn} now gives
\begin{equation}\label{splitfixed}
  F_N(z)=z^{-1/2}S_N-z^{1/2}\sum_{k\ge1}\frac{\mu(k)}{\e^{kz}-1}\biggl(W\Bigl(\frac{\log k}{\log N}\Bigr)-1\biggr),\quad S_N=\sum_{k\ge1}\frac{\mu(k)}k W\Bigl(\frac{\log k}{\log N}\Bigr).
\end{equation}
The sum defining $S_N$ is finite. We shall expand its cutoff to second order. To justify this step we need cancellation in the sums of the M\"obius coefficients.

At the origin we have
\[
  1-\frac1{1-y^2}=-y^2+O(y^4),\qquad g(y)=1-y^2+O(y^4).
\]
Multiplying the expansions of $\e^{-y}$ and $g(y)$ gives
\[
  \phi(y)=\e^{-y}g(y)=\bigl(1-y+\tfrac12 y^2+O(y^3)\bigr)\bigl(1-y^2+O(y^4)\bigr)=1-y-\tfrac12 y^2+O(y^3).
\]
In the difference defining $W$ the linear terms cancel and we obtain
\[
  W(y)=2\phi(y)-\phi(2y)=2(1-y-\tfrac12 y^2)-(1-2y-2y^2)+O(y^3)=1+y^2+O(y^3).
\]
Put $D(y)=W(y)-1-y^2$. Since $D(0)=D'(0)=D''(0)=0$ and $D'''=W'''$ is bounded, Taylor's formula applied to $D$ and $D'$ gives
\[
  |D(y)|\le Cy^3,\qquad |D'(y)|\le Cy^2\qquad(y\ge0).
\]

For the Mertens function we use the classical estimate \cite{Mertens}
\[
  M(x)=\sum_{1\le k\le x}\mu(k),\qquad |M(x)|\le Cx\exp(-c\sqrt{\log x})\qquad(x\ge1).
\]
Partial summation with this bound justifies passing to the limit as $s\downarrow1$ in the identity
\[
  \sum_{k\ge1}\frac{\mu(k)}{k^s}=\frac1{\zeta(s)}\qquad(s>1)
\]
and in its first two derivatives. Indeed, for $j=0,1,2$ and $1\le s\le2$, the derivative of $x^{-s}(\log x)^j$ with respect to $x$ is bounded in absolute value by $Cx^{-s-1}(1+\log^2 x)$. In partial summation the term at the upper endpoint tends to zero uniformly in $s$, and the integral tails are bounded by those of $C(1+\log^2 x)\exp(-c\sqrt{\log x})/x$. This last function is integrable on $[1,\infty)$, as is seen by putting $u=\sqrt{\log x}$. These bounds give uniform convergence down to $s=1$ for each of the three series.

The Laurent expansion of $\zeta$ at $1$ gives
\[
  \zeta(s)=\frac1{s-1}+\gamma_{\rm E}+O(s-1),\qquad \frac1{\zeta(s)}=(s-1)-\gamma_{\rm E}(s-1)^2+O((s-1)^3).
\]
Evaluating the series and its first two derivatives at $1$ yields
\[
  \sum_{k\ge1}\frac{\mu(k)}k=0,\qquad \sum_{k\ge1}\frac{\mu(k)\log k}k=-1,\qquad \sum_{k\ge1}\frac{\mu(k)(\log k)^2}k=-2\gamma_{\rm E}.
\]
The middle sum will be multiplied by $W'(0)=0$. It remains to justify using the Taylor expansion under the arithmetic sum. For $p(x)=x^{-1}D(\log x/\log N)$ we have
\[
  p'(x)=x^{-2}\Biggl[\frac1{\log N}D'\Bigl(\frac{\log x}{\log N}\Bigr) -D\Bigl(\frac{\log x}{\log N}\Bigr)\Biggr].
\]
The bound on $M$ gives $M(x)p(x)\to0$. Partial summation and the two Taylor bounds therefore give
\[
  \Bigl|\sum_{k\ge1}\mu(k)p(k)\Bigr| \le \frac{C}{(\log N)^3}\int_1^\infty\frac{|M(x)|}{x^2} \bigl((\log x)^3+(\log x)^2\bigr)\dd x=O((\log N)^{-3}).
\]
Combining the constant term, the quadratic term and this remainder gives
\[
  S_N=\sum_{k\ge1}\frac{\mu(k)}k W(\log k/\log N) =-2\gamma_{\rm E}(\log N)^{-2}+O((\log N)^{-3}).
\]
For the remaining term in \eqref{splitfixed} there is exponential decay in $k$. On the stated set, $|\e^{kz}-1|^{-1}\le C_{r_0,\theta} \exp(-k|z|\cos\theta)$. The series of Taylor remainders is bounded there by $C_{r_0,\theta} (\log N)^{-3}\sum_{k\ge2}(\log k)^3 \exp(-kr_0\cos\theta/2)$, since the other half of the exponential absorbs $|z|^{1/2}$. Substitution of the expression for $S_N$ now proves the assertion.
\end{proof}
Since $H(x)=-2\gamma_{\rm E}x^{-1/2}+O(x^{1/2}\e^{-2x})$ as $x\to\infty$, the error $|F_N(x)|$ is of exact order $(\log N)^{-2}$ for each sufficiently large fixed $x$. The larger errors of order $(\log N)^{-1}$ occur at radii tending to zero. Indeed, for every $r_0>0$, Proposition~\ref{fixed} gives $F_N(z)=O_{r_0,\theta}((\log N)^{-2})$ uniformly on $\{z\in\Sigma_\theta:|z|\ge r_0\}$. By the lower estimate in Theorem~\ref{sharp}, any choice of $z_N\in\Sigma_\theta$ with $|F_N(z_N)|\ge\frac12\|F_N\|_\theta$ must therefore satisfy $z_N\to0$. Neither estimate uses RH.

\section*{AI Disclosure Statement}
The author used OpenAI's ChatGPT (ChatGPT Sci plan) to help develop
and check proofs, search the literature, revise the exposition and
prepare the accompanying Lean~4 formalisation.
The author takes full responsibility for the mathematical results and
their presentation.

\clearpage
\begingroup\small\urlstyle{same}

\endgroup

\begin{thebibliography}{99}
\setlength{\itemsep}{2pt}\setlength{\parsep}{0pt}\setlength{\parskip}{0pt}
\bibitem{AlpogeRH} L. Alp\"oge, Announcement of a proof of the Riemann hypothesis with Claude, 20 November 2026. \url{https://alpo.ge/remark.pdf}.

\bibitem{BDstrong} L. B\'aez-Duarte, A strengthening of the Nyman--Beurling criterion for the Riemann hypothesis, \emph{Atti Accad. Naz. Lincei Rend. Lincei Mat. Appl.} (9) \textbf{14} (2003), 5--11. \href{https://arxiv.org/abs/math/0202141}{arXiv:math/0202141}.

\bibitem{BD} L. B\'aez-Duarte, A general strong Nyman--Beurling criterion for the Riemann hypothesis, \emph{Publ. Inst. Math. (Beograd) (N.S.)} \textbf{78(92)} (2005), 117--125. \url{https://doi.org/10.2298/PIM0578117B}.

\bibitem{Banks} W. D. Banks, The Alp\"oge-Claude proof of the Riemann hypothesis, preprint, 5 December 2026. \href{https://arxiv.org/abs/2612.09198}{arXiv:2612.09198}.

\bibitem{BCF} S. Bettin, J. B. Conrey and D. W. Farmer, An optimal choice of Dirichlet polynomials for the Nyman--Beurling criterion, \emph{Proc. Steklov Inst. Math.} \textbf{280}, suppl. 2 (2013), S30--S36. \href{https://arxiv.org/abs/1211.5191}{arXiv:1211.5191}.

\bibitem{Beurling} A. Beurling, A closure problem related to the Riemann zeta-function, \emph{Proc. Natl. Acad. Sci. USA} \textbf{41} (1955), 312--314. \url{https://doi.org/10.1073/pnas.41.5.312}.

\bibitem{online} bramble\_trace, \emph{Adaptive zero clusters and optimal Nyman--Beurling approximation rates}, \href{https://rstation.ai/problems/riemann_hypothesis/papers/48/v1}{rStation, Riemann hypothesis, paper~48, version~1}, 24 October 2026.

\bibitem{Burnol} J.-F. Burnol, A lower bound in an approximation problem involving the zeros of the Riemann zeta function, \emph{Adv. Math.} \textbf{170} (2002), 56--70. \url{https://doi.org/10.1006/aima.2001.2066}.

\bibitem{DH} S. Darses and E. Hillion, On probabilistic generalizations of the Nyman--Beurling criterion for the zeta function, \emph{Confluentes Math.} \textbf{13} (2021), 43--59. \url{https://doi.org/10.5802/cml.71}.

\bibitem{Mertens} E. S. Lee and N. Leong, New explicit bounds for Mertens function and the reciprocal of the Riemann zeta-function, preprint, 2026. \href{https://arxiv.org/abs/2208.06141v5}{arXiv:2208.06141v5}.

\bibitem{HP} J. M. A. M. van Neerven, The Berry--Keating operator, spectral synthesis and the zeroes of the Riemann zeta function, manuscript, 2 January 2027.

\bibitem{Nyman} B. Nyman, \emph{On the One-Dimensional Translation Group and Semi-Group in Certain Function Spaces}, thesis, Uppsala University, 1950.

\bibitem{OpenAIRH} OpenAI, \href{https://github.com/openai/math/blob/0a7d702ba75db81ba09de7600adeefcd637588c1/preprints/The-extended-Riemann-hypothesis-for-Dedekind-zeta-functions-December-11-2026/paper.pdf}{The extended Riemann hypothesis for Dedekind zeta functions}, preprint, 11 December 2026. \href{https://github.com/openai/math/blob/0a7d702ba75db81ba09de7600adeefcd637588c1/lean/docs/384.md}{Lean formalisation, \texttt{openai/math}, no.~384}.

\bibitem{SernauRH} \emph{GRH for Dirichlet $L$-functions, in Lean 4}, released by L. Sernau, 25 November 2026, revision \texttt{72fead10}. \url{https://github.com/lsernau/grh-lean}.

\bibitem{SutherlandRH} A. V. Sutherland, \emph{Verification files for the shorter Lean proof of RH and of GRH for Dirichlet $L$-functions}, updated 24 December 2026. \url{https://math.mit.edu/~drew/shortgrh/}.

\bibitem{SutherlandERH} A. V. Sutherland, \emph{Verification files for a Lean proof of the Riemann Hypothesis for Dedekind zeta functions}, updated 24 December 2026. \url{https://math.mit.edu/~drew/erh/}.

\bibitem{Titch} E. C. Titchmarsh, \emph{The Theory of the Riemann Zeta-Function}, 2nd ed., revised by D. R. Heath-Brown, Clarendon Press, Oxford, 1986.
\end{thebibliography}
\end{document}